\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{booktabs,tabularx,needspace}
\usepackage{tikz}
\definecolor{ink}{RGB}{23,67,98}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{
  pdftitle={The Query Depth of Parallel Convex Minimization on the Euclidean Ball},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Adaptive query complexity of Lipschitz convex minimization},
  bookmarksnumbered=true
}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\allowdisplaybreaks[1]
\title{The Query Depth of Parallel Convex Minimization\\on the Euclidean Ball}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 19, 2026 (expanded December 22, 2026)}

\begin{document}
\maketitle
\setlength{\abovedisplayskip}{6.5pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{6.5pt plus 2pt minus 3pt}

\begin{abstract}
At accuracy $\varepsilon=1/d$, a convex $1$-Lipschitz function on the Euclidean
unit ball in $\mathbb R^d$ can be minimized in $\widetilde O(\sqrt d)$ adaptive
rounds of polynomially many parallel queries. This disproves the optimality
conjecture of Bubeck, Jiang, Lee, Li and Sidford, whose proposed rate
$d^{1/3}\varepsilon^{-2/3}$ gives $d$ rounds. Even for smooth strictly convex
functions, $\Omega(\sqrt{d\log d})$ rounds are necessary at this accuracy.
For every fixed $\alpha>0$, the optimal depth at $d^{-\alpha}$ is
$d^{\min\{2\alpha,1/2\}+o(1)}$ under a sufficiently large fixed polynomial
width bound. The algorithm optimizes the center and covariance of a Gaussian
together, using each solution to set the coordinates of the next problem.
Either exact values or arbitrary interior subgradients suffice, with polynomial
sequential work per round. The error is at most $\varepsilon$ in expectation
and with probability at least $.99$. For fixed $k\ge2$, we also determine how
far $k-1$ rounds improve on the error $1/\sqrt k$ under such a width bound.
The improvement has order $(\log d)/d$.

A companion four-kernel Lean~4 formalization certifies the core quadratic-form, path-gap, and abstract feasibility reductions, while continuous Gaussian-measure and sequential bit-work arguments remain analytic.
\end{abstract}

\section*{How much can one batch accomplish?}
\addcontentsline{toc}{section}{How much can one batch accomplish?}

Suppose we want to minimize a convex function to error $1/d$. We can ask
polynomially many questions at once, but each new batch must wait for the
preceding replies. How many times must we wait?

At first sight the answer should be close to $d$. An isotropic Gaussian narrow
enough to smooth a $1$-Lipschitz function to error $\varepsilon$ has standard
deviation of order $\varepsilon/\sqrt d$ in each direction. A batch of gradients
can describe the smoothed function locally. At this radius the familiar
$2/3$ power in accelerated ball optimization gives
$(\sqrt d/\varepsilon)^{2/3}$ rounds up to logarithms
\cite{BJLLS,Ball,ReSQue,JST}. Bubeck, Jiang, Lee, Li and Sidford
\cite[\S1.2]{BJLLS} conjectured that this dependence is optimal over a range
including $1/d$.

We show that the dimension exponent stops growing at $1/2$. At $1/d$ the
upper bound beats the prediction by a polynomial factor even if we keep only
the gradient interface of the conjecture. This comparison concerns adaptive
rounds. The price is a large polynomial number of queries and local operations.
Figure~\ref{fig:depth} shows where the powers separate.

The choice of shape matters even for $f(x)=|x_1|$ on $\mathbb R^d$.
For standard Gaussian $W$ we have $\mathbb E f(RW)=\sqrt{2/\pi}\|R^\top e_1\|$.
Only the spread in the first direction costs anything. We let the objective
itself determine which directions to shrink. The difficulty is to learn the
next shape in few rounds when a single change of coordinates can make the
previous samples useless.

There is also a question at the opposite end of the accuracy range. At error
$1/2$, three rounds suffice and two eventually fail. The ideal last-iterate
bound of Zamani and Glineur~\cite{ZG} gives exactly $1/2$ after three steps.
At equality even an arbitrarily small estimation error could matter. We show
how simultaneous probes buy a strict margin and determine its order in $d$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.71\linewidth,y=3.75cm,font=\small,
                    line cap=round,line join=round]
  \draw[->] (0,0) -- (1.18,0) node[right] {$\alpha$};
  \draw[->] (0,0) -- (0,1.14) node[above] {Depth exponent};
  \draw[gray!60,thin,densely dotted] (0,.5) -- (.25,.5) -- (.25,0);
  \draw[gray!60,thin,densely dotted] (0,1) -- (1,1) -- (1,0);
  \foreach \x/\t in {.25/{1/4},.5/{1/2},1/{1}}{
    \draw (\x,0) -- ++(0,-.022) node[below] {$\t$};
  }
  \foreach \y/\t in {.5/{1/2},1/{1}}{
    \draw (0,\y) -- ++(-.009,0) node[left] {$\t$};
  }
  \node[below left] at (0,0) {$0$};
  \draw[black!75,line width=1pt,dash pattern=on 4pt off 3pt]
     (.25,.5) -- (1,1);
  \fill[black!75] (1,1) circle (1.65pt);
  \node[anchor=south east,inner sep=1pt] at (.70,.88)
     {BJLLS\quad $(1+2\alpha)/3$};
  \draw[ink,line width=1.35pt,->] (0,0) -- (.25,.5) -- (1.16,.5);
  \draw[draw=ink,fill=white] (0,0) circle (1.7pt);
  \fill[ink] (.25,.5) circle (1.9pt);
  \fill[ink] (1,.5) circle (1.9pt);
  \node[above left,inner sep=2pt] at (.125,.25) {$2\alpha$};
  \node[below] at (.64,.48) {Optimal exponent $1/2$};
  \draw[<->,thin] (1.045,.52) -- (1.045,.98)
     node[midway,right] {$1/2$};
\end{tikzpicture}
\caption{Query depth at $\varepsilon=d^{-\alpha}$ for fixed $\alpha>0$.
For sufficiently large fixed polynomial width the solid curve gives the optimal exponent. The dashed segment shows
the conjecture in the proceedings version of~\cite[\S1.2]{BJLLS}.
The arXiv formulation starts at $\alpha=1/2$.
At $\alpha=1$ the exponents differ by $1/2$.
At $\alpha=1/4$ they coincide.}
\label{fig:depth}
\end{figure}

\subsection*{Oracle model and main results}
\addcontentsline{toc}{subsection}{Oracle model and main results}

Fix $d\ge1$, $K=\{x\in\mathbb R^d:\|x\|_2\le1\}$ and a convex Euclidean $1$-Lipschitz $f:K\to\mathbb R$
before any private random draw. Write $f_*=\min_K f$. A round fixes all its queries before receiving
any reply. Use one of two interfaces throughout. A value query at $x\in K$ returns $f(x)$ exactly. A
subgradient query at $\|x\|_2<1$ returns any $g$ such that $f(y)\ge f(x)+g^\top(y-x)$ for every $y\in
K$. The reply rule may depend on the past and the entire current batch, with no access to unused
private bits. All later batches and the output may depend on earlier replies and private randomness.
We require the relevant events and expectations to be measurable. For every fixed objective and
admissible reply rule our algorithms always output $X\in K$ and give both
\[
 \Pr\{f(X)-f_*\le\varepsilon\}\ge .99,
 \qquad \mathbb E[f(X)-f_*]\le\varepsilon.
\]
A lower bound for a stronger interface applies by restriction. In particular, on our smooth
witnesses the gradient is the only interior subgradient. The problem imposes no uniform bound on
the Lipschitz constant of the gradient. An output need not have been queried.
For $0<\varepsilon<1$ put
\[
 D_d=\log(2d),\qquad b_d=\sqrt{d/D_d},\qquad
 \ell=\log(1/\varepsilon),\qquad L=D_d+\ell,\qquad J_L=\log(2+L).
\]
Logs are natural unless specified. For $\varepsilon=1$ return $0$. This costs no rounds since
$f(0)-f_*\le1$.

\noindent\textbf{Budgets and input.}\enspace Width $Q$ counts queries per round. A fixed polynomial cap can be majorized by $(2d/\varepsilon)^a$ for
a fixed $a\ge1$. Fix the cap before taking limits in $d$. Choosing a new exponent at each dimension
could pay for an entire $\varepsilon$-net in one batch. Depth counts adaptive oracle rounds. Every upper bound includes unsuccessful executions.
The local work includes the random bits and rational arithmetic. At the oracle boundary we allow unit-cost
exact subtraction $f(x)-f(0)$ before rounding and comparisons of relative values or subgradient
coordinates with rationals. We impose no bit bound on the additive offset. Our polynomial work bound is in
$d,1/\varepsilon$ and includes all bit operations away from this boundary. For
$\varepsilon\ge d^{-b}$ with fixed $b$, it is at most $d^c$ eventually for some fixed $c=c(b)$.
No width polynomial in $d$ alone is inferred for arbitrary smaller tolerances.

Theorem~\ref{thm:A} needs only a dyadic tolerance $\bar\varepsilon\in(\varepsilon/2,\varepsilon]$
supplied by its exponent. Use it in place of $\varepsilon$ throughout \S\S\ref{sec:0.1}--\ref{sec:0.3}
and \S\S\ref{sec:1}--\ref{sec:8}. All three cost scales change by at most universal factors, and both guarantees for the
smaller tolerance imply those requested. The integer algorithm in Theorem~\ref{thm:C} takes
$N=\lceil\varepsilon^{-2}\rceil$ as input. Section~\ref{sec:0.4} gives equivalent exact comparisons,
including the rule at equality. No computation on an unspecified real input is required.

\Needspace{6\baselineskip}
\begin{theorem}[Upper bounds]\label{thm:A}
For either interface, a uniform randomized algorithm achieves both guarantees with worst-case depth
\[
 O\!\left(\min\left\{
  \varepsilon^{-2},\quad (b_d/\varepsilon)^{2/3},\quad
  \sqrt d\, L^{11/4} J_L^{-1/4}
 \right\}\right).
\]
One fixed polynomial in $2d/\varepsilon$ bounds width and sequential local work
per round on every branch.
\end{theorem}

The degree is large. The depth counts oracle rounds only. To select a branch,
replace positive logs by comparable
integer bit lengths and round positive roots up within a constant factor, or compare fixed powers after
clearing roots. The proofs are in \S\S\ref{sec:0.2}, \ref{sec:0.3} and \ref{sec:1}--\ref{sec:8}, respectively.

\Needspace{6\baselineskip}
\begin{theorem}[Lower bounds]\label{thm:B}
Fix $a\ge1$ and suppose $Q\le(2d/\varepsilon)^a$. For every fixed $b>0$ and $d^{-b}\le\varepsilon<1$,
the required number of rounds, even with joint exact values and gradients, is
\[
 \Omega_{a,b}\!\left(\min\left\{
 \varepsilon^{-2},\quad b_d\left(1+\log_+\frac{1}{\varepsilon\sqrt{b_d}}\right)
 \right\}\right),\qquad \log_+ x=\max(0,\log x).
\]
Under the same width bound $Q\le(2d/\varepsilon)^a$, if $\ell\ge(1/4+c)\log d$ for fixed $c>0$, the
lower bound is $\Omega_{a,c}(\min\{\sqrt{d\ell},d\})$ without an inverse-polynomial restriction on
$\varepsilon$. Each bound holds separately for success probability at least $2/3$ and for expected
error at most $\varepsilon$. For each criterion and strategy a fixed smooth strictly convex objective suffices.
Smoothness constants may depend on the parameters. Section~\ref{sec:9} proves the stronger finite
assertion for entire neighborhoods and derives both orders.
\end{theorem}

\Needspace{7\baselineskip}
\begin{theorem}[The integer depth]\label{thm:C}
For every $d$ both guarantees hold in $\lceil\varepsilon^{-2}\rceil-1$ rounds
with at most two interior subgradients or $2d+3$ values per round and
polynomial work. For every fixed $0<\varepsilon<1$ the matching lower bound
holds in all sufficiently large dimensions for each fixed polynomial width cap.

Under any such cap admitting the upper algorithm the optimum, for either
guarantee or both, is $(1+o(1))\varepsilon^{-2}$ if $\varepsilon\to0$ and
$\varepsilon^{-2}=o(b_d)$. At $\varepsilon=k^{-1/2}$ it is eventually exactly
$k-1$ for integers $2\le k=o(b_d^{2/3})$.
\end{theorem}

To measure what happens between consecutive integers, fix one interface and
let $R_{k,Q}(d)$ be the infimum error attainable with at most $k-1$ rounds of
width at most $Q$, requiring both guarantees uniformly over the objectives and
reply rules. We allow unlimited local work in the infimum. The upper bounds
below have polynomial work.

\Needspace{9\baselineskip}
\begin{theorem}[The gain at fixed depth]\label{thm:width}
Fix an integer $k\ge2$ and constants $c,\gamma>0$. As $d\to\infty$,
\[
 \frac1{\sqrt k}-R_{k,Q}(d)=
 \begin{cases}
  \Theta_{k,c}\bigl(\log(2Q)/d\bigr)
       &\text{for subgradients, }2\le Q\le d^c,\\
  \Theta_{k,c,\gamma}(D_d/d)
       &\text{for values, }d^{1+\gamma}\le Q\le d^c .
 \end{cases}
\]
The same orders hold for success probability $.99$ or $2/3$ alone.
For expectation alone they hold in the stated value range and for
$d^\gamma\le Q\le d^c$ subgradients, allowing dependence on $\gamma$.
\end{theorem}

Thus a pair of subgradients already saves order $1/d$ at fixed depth for the
joint guarantee. A polynomially growing number saves order $(\log d)/d$.
For the lower bounds see \S\ref{sec:9.9}, and for the algorithms and the
comparison at moving tolerances see \S\ref{sec:0.4}.

\subsection*{Phase diagram}
\addcontentsline{toc}{subsection}{Phase diagram}

Fix one interface and a polynomial width cap large enough for Theorems~\ref{thm:A} and~\ref{thm:C}. Require
expected error at most $\varepsilon$, success probability at least $0.99$, or both. Let $T$ be the
minimum worst-case number of rounds. All the following orders and eventual equalities also hold with
success threshold $2/3$. Use exact threshold comparisons as in \S\ref{sec:0.4}.
They also supply the dyadic input of A by testing $j=4^k$ for successive $k\ge0$. The lower estimates
also hold for every smaller fixed cap. In the inverse-polynomial range write
$x=1/(\varepsilon\sqrt{b_d})$. Substituting $\varepsilon^{-2}=b_dx^2$ in A and B yields the single
comparison
\[
 \min\{x^2,1+\log_+x\}\ \lesssim_{a,b}\ \frac{T}{b_d}\
 \lesssim\ \min\{x^2,x^{2/3},\sqrt{D_d}\,L^{11/4}J_L^{-1/4}\}.
\]
The bounds agree in order for bounded $x$ since $\min\{x^2,1+\log_+x\}$ is then comparable to $x^2$.
Constants in Table~\ref{tab:rates} may depend on fixed exponents, comparison constants and the cap.

\begin{table}[htbp]
\centering
\caption{Query depth for a sufficiently large fixed polynomial width cap. The first row is an eventual equality.}\label{tab:rates}
\smallskip
\small\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.35}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
\textbf{Accuracy as $d\to\infty$} & \textbf{Lower bound} & \textbf{Upper bound} \\
\midrule
Fixed $0<\varepsilon<1$ & $\lceil\varepsilon^{-2}\rceil-1$ & $\lceil\varepsilon^{-2}\rceil-1$ \\
$\varepsilon\to0$, $\varepsilon^{-2}=o(b_d)$ & $(1-o(1))\varepsilon^{-2}$ & $\lceil\varepsilon^{-2}\rceil-1$ \\
$\varepsilon\asymp b_d^{-1/2}=(D_d/d)^{1/4}$ & $\Omega(b_d)$ & $O(b_d)$ \\
$\varepsilon=d^{-1/4}$ & $\Omega(\sqrt{d/D_d}\,\log D_d)$ & $O(\sqrt d/D_d^{1/3})$ \\
$\varepsilon=d^{-\alpha}$, fixed $\alpha>1/4$ & $\Omega(\sqrt{dD_d})$ & $O(\sqrt d\,D_d^{11/4}/(\log D_d)^{1/4})$ \\
\bottomrule
\end{tabular*}
\end{table}

The second row of Table~\ref{tab:rates} includes $1/\log^p d$ for fixed $p>0$ and $d^{-\alpha}$ for $0<\alpha<1/4$. In the
fourth row $x=D_d^{1/4}$, so the quotient of the displayed upper and lower scales has order
$D_d^{1/6}/\log D_d$. In the last row $\ell=\alpha\log d$, and the quotient has order $D_d^{9/4}/(\log
D_d)^{1/4}$, including at $1/d$. The constant from \S\ref{sec:9.7} need not be uniform as
$\alpha\downarrow1/4$.

Taking logarithms gives, for every fixed $\alpha>0$ at $\varepsilon=d^{-\alpha}$,
\[
 \theta(\alpha)=\lim_{d\to\infty}\frac{\log T}{\log d}
                =\min\{2\alpha,1/2\}.
\]
At $\alpha=1/6$ this gives exponent $1/3$. At $\alpha=1/4$ we have both $\theta(\alpha)=1/2$ and
$T/\sqrt d\to0$. The logarithmic saving is invisible to the exponent.

\subsection*{Why the high-accuracy bound has a square root}
\addcontentsline{toc}{subsection}{Why the high-accuracy bound has a square root}

\noindent\textbf{A convex problem in a moving frame.}\enspace
Let $h$ be a smooth regularization of an extension of $f$. At inverse
temperature $A$ we minimize
\[
          A\,\mathbb E h(x+RW)-\log|\det R|
\]
over nonsingular Gaussian laws. The determinant rewards spread in directions
where the objective changes little. We double $A$ and express every candidate
in the form $x+R(u+PW)$ with $P$ symmetric positive definite. In these
coordinates the previous law is $(0,I)$ and the new objective is convex.
A constrained solve suffices at each doubling. The gap need only be $O(d)$
for the final conversion to function error. We solve the constrained problem
more accurately to transfer stationarity to the next frame.

\medskip
\noindent\textbf{What a failed prediction tells us.}\enspace
Write $(q,P_*)$ for the constrained minimizer. At each trial we predict
$(q,P_*)$ and move a fraction of order $1/H$ towards the prediction.
A single batch approximates the objective on a neighborhood of this trial
point, allowing a change of constant Frobenius norm in the factor and of
order $\sqrt L$ in the mean. A local solve either contracts the gap or
rules out a ball of predictions. Normalize the target to
$(X_*,Y_*)=(q/H_x,P_*/H)$, with $H_x\asymp H\sqrt L$, so that every
excluded ball has constant radius.

Ordinary projection would count these cuts by charging
$\|X_*\|^2+\|Y_*\|_F^2$. The bound on $\|q\|$ in \S\ref{sec:2.2} is of
order $d\sqrt L$, so the mean alone could cost order $d^2/H^2$.
Instead we pay a quadratic cost only for the factor. For the mean we use a
linear expression in the unknown $X_*$, with a vector $c_i$ chosen before
prediction $i$. We call $c_i$ the price. The next lemma isolates why a
\emph{signed} estimate is useful.

\begin{lemma}[Counting rejected trials]\label{lem:account}
Let $\beta>0$. Suppose every prefix of $j$ cuts, including $j=0$, satisfies
\[
 j/(2\beta)\le B_*+\sum_{i\le j}v_i^\top(X_*-c_i).
\]
Suppose also that a nonnegative potential starts at most at $W_0$, never
increases between cut draws, and has conditional expected increment at draw
$i$ at most $-\kappa v_i^\top(X_*-c_i)+e$, where $\kappa>0$ and $e\ge0$.
The vectors are fixed before each draw. Assume integrability and at most
$T$ trials. The probability of reaching $s\ge1$ cuts is at most
\[
                  \frac{2\beta}{s}\bigl(B_*+(W_0+Te)/\kappa\bigr).
\]
\end{lemma}
\begin{proof}
Stop at the $s$th cut or termination, padding the remaining trials by holds.
Taking successive conditional expectations bounds the expected signed sum by
$(W_0+Te)/\kappa$. Apply the prefix inequality and Markov's inequality to
the stopped cut count.
\end{proof}

In \S\ref{sec:4}, two minimizations at each cut give the prefix bound
\eqref{eq:8} with $B_*=1/\beta+\|Y_*\|_F^2/2$. The second minimization
selects $v_i$ so that a change in a log determinant pays for \emph{both}
endpoints of the step. Sections~\ref{sec:5}--\ref{sec:6} construct the
potential with $W_0=O(d)$ and negligible $Te$. With
$\nu\asymp\sqrt{L/\log(2+L)}$, the drift coefficient is
$\kappa\asymp H/(L^2\nu)$. Thus the two main costs per doubling are
\[
 \underbrace{O(LH)}_{\text{accepted trials}}
 \qquad\text{and}\qquad
 \underbrace{O(dL^2\nu/H)}_{\text{cuts at constant failure probability}} .
\]
The factor term $O(d\sqrt{dL}/H^2)$ is smaller at the balance
$H\asymp\sqrt{dL\nu}$. With $O(L)$ doublings the resulting depth is
$O(\sqrt d\,L^{11/4}/\log^{1/4}(2+L))$. Section~\ref{sec:6} turns the
count into a worst-case cap with small failure probability, even when the
oracle coordinates all ties across parallel copies.

\medskip
\noindent\textbf{Where the price comes from.}\enspace
A second Gaussian experiment makes the unknown mean appear in the derivative
of a nonnegative tangent error. Its derivative has the form $b-\eta Gq$,
where $b$ and the curvature matrix $G$ can be estimated before choosing
$v_i$. Moving along $G^{-1}v_i$ then gives the desired pairing.
We transfer a rank-one part of the Gaussian covariance to a random change in
the mean. A signed tilt produces the derivative exactly in expectation.
Positive quadrature suffices for the smoothed integrands.

The remaining obstacle is that $G$ changes after the draw. For a fixed
accumulated matrix $D$, two rank-one bounds pointing in different directions
cannot be compared by enlarging a constant. We put the curvature into the
prediction metric itself. The identity
\[
 (D+G^{-1})^{-1}=G(G+D^{-1})^{-1}D^{-1}
\]
then gives the same column in the covariance change and the change of a
shifted inverse. Its second-order remainder controls an exponential trace.
Section~\ref{sec:5.3} keeps this alignment even with measurements in place
of $G$.

\medskip
\noindent\textbf{Lower bounds and the two boundary cases.}\enspace
A point in the span of the known directions has zero residual. Its
arbitrarily small transverse displacements can still reveal a hidden slope.
Section~\ref{sec:9} adds a positive coordinate inside a support maximization
to obtain equality on whole neighborhoods. For long runs the scores decay
geometrically. For short runs we tilt each linear score by a support whose
slope in the hidden direction is small. This is what makes the loss
quadratic in the hiding angle. In the other direction, \S\ref{sec:0}
reuses one batch throughout a ball to save a logarithmic factor at
$d^{-1/4}$. Section~\ref{sec:0.4} uses opposite probes to measure the
spread of almost active slopes. The square of this spread pays for the
improvement at fixed depth.

\medskip
\noindent\textbf{Related results.}\enspace
The conjectured rate, the oracle comparison and the classical special cases
are discussed in \S\ref{sec:11}. Two companion papers by the authors
\cite{LP,Bodies} apply the Euclidean Gaussian algorithm to other geometries
and reproduce its proof in their appendices. Those applications share the
argument here. The present analysis also treats the fixed-depth improvement
and the integer transition on the Euclidean ball.
Selected round counts and matrix inequalities have Lean~4 proofs under
explicit hypotheses. Section~\ref{sec:12} gives the scope of these checks.

\Needspace{10\baselineskip}
\section{Scales and execution order}\label{sec:1}

Through \S\ref{sec:8} use the dyadic tolerance $\bar\varepsilon$ of Theorem~\ref{thm:A}. Take the least
positive integer $h_0$ with $h_0^4\ge65536+\lceil\log_2(2d/\varepsilon)\rceil$, and set
$\lambda=h_0^4$, $n=2^\lambda$, $D_0=\lceil\sqrt d\rceil$. Then $\lambda=\Theta(L)$ and
$2^{65536}(2d/\varepsilon)\le n\le(2^{65537}2d/\varepsilon)^2$. Indeed $h_0\ge17$ and
$(h_0/(h_0-1))^4\le(17/16)^4<2$. Integer doubling and comparisons suffice.

For the third term of Theorem~\ref{thm:A} put
\[
 k=\lfloor\log_2\lambda\rfloor,\qquad
 \nu=\lceil\sqrt{\lambda/k}\rceil,\qquad
 m_{\rm quad}=4096\nu^2 .
\]
Here $k\ge16$. The bounds $\sqrt{\lambda/k}\le\nu<2\sqrt{\lambda/k}$ imply $4096\lambda\le m_{\rm quad}
k$ and $m_{\rm quad}<1024\lambda$. Set
\begin{equation*}
\begin{aligned}
 H&=D_0\sqrt\lambda\lceil\sqrt\nu\rceil,& H_x&=\sqrt\lambda\,H,& r&=1/1024,&
 \theta&=r/(4H),\\
 N&=128\lambda,&\rho&=1/64,&\eta&=\rho/(4N^2)=2^{-22}\lambda^{-2},\\
 B&=2^{12}\sqrt\lambda,& L_0&=256\nu,&a&=1/8,&\beta&=4096,\\
 N_{\rm acc}&=1024\lambda/\theta=2^{22}\lambda H,&
 T&=2^{70}\lambda H<n^4,& k_{\rm rep}&=16\lambda .
\end{aligned}
  \tag{1}\label{eq:1}
\end{equation*}

Here $a$ is the lower eigenvalue bound used before inversion. Write $u$ for a chart mean and $P$ for
its symmetric factor. Matrix norms are operator norms unless marked F. On pairs use the Euclidean and
Frobenius product metric. Write $\langle A,B\rangle=\operatorname{tr}(A^\top B)$ for matrices. Gaussian
innovations are independent standard normals unless sharing is specified.

The following notation separates changes of coordinates from the inverses used to price a cut. All notation in these sections is local to the Gaussian algorithm.

\begin{center}
\small\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.35}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Symbol} & \textbf{Meaning in \S\S\ref{sec:1}--\ref{sec:8}} \\
\midrule
$R$ & Physical factor of the current Gaussian law. It may be nonsymmetric. \\
$P$ & Symmetric positive chart factor. A recorded solution updates $R$ to $R\hat P$. \\
$D$, $R_0=D^{-1}$, $R_1=D_+^{-1}$ & Accumulated mean matrix and its inverses before and after adding both displacements of the cut. \\
$G$, $\widehat G$ & True averaged curvature at the parent and its measured value. \\
$U=G^{-1}$ & Unshifted inverse in the ideal price and drift. \\
$V=(G+R_0)^{-1}$ & Shifted parent inverse in the trace and its derivative $Q$. The shifted child inverse $V'=(G'+R_1)^{-1}$ enters only at settlement. \\
$K_j=(D+\widehat G^{-1})^{-1}$ & Measured metric shared by both minimizations of cut $j$. \\
\bottomrule
\end{tabularx}
\end{center}

Hats on $U,V$ mean substitution of $\widehat G$ for $G$ with the \emph{same} parent $R_0$. Local
Gaussian integration variables are specified separately.

\noindent\textbf{Execution order.}\enspace
There are $4\lambda$ doublings. At each doubling we solve one constrained problem in
the current coordinates. Try all guesses for its optimum value in parallel with $k_{\rm rep}$
copies per guess. The correct guess is used only in the analysis.

The round count comes from two kinds of progress. For the correct guess and accurate data,
each acceptance contracts the gap by a factor $1-\theta$ up to the additive errors
in \S\ref{sec:3}. Thus $O(\lambda H)$ acceptances suffice. Each rejection yields
a signed contribution to \eqref{eq:8}. We will give that sum an expected cost of order
$d/\kappa$, where $\kappa=\eta H_x/(B L_0)$ is the coefficient in \eqref{eq:20}.
Balancing $\lambda H$ with $d\lambda^2\nu/H$ explains the choice of $H$ in \eqref{eq:1}.
The process in \S\ref{sec:6} turns this balance into a deterministic cap and a bound on failure.

\begin{enumerate}
\setlength{\itemsep}{.25em}
\item Each copy starts at $(0,I)$ in chart coordinates with empty cuts, $D=I$ and $(M,S)=(0,0)$. Initially
and after a cut use one auxiliary batch for the curvature and price inputs. Test the lower guard,
settle the scalar of \S\ref{sec:5.3} on a pass, test the covariance, then compute the price and the
common prediction metric.
\item Predict by convex minimization, mix with the current iterate and use one ordinary batch for a local
minimization and comparison. Acceptance updates only the current iterate and acceptance count. Reuse
the prediction and price until a cut. Finish at $N_{\rm acc}$ acceptances.
\item On rejection form a separating direction and solve the second prediction problem. Update the cut data
and obtain a column $v$. Check the covariance budget. Draw a fresh private biased scalar \emph{after}
all replies and decisions for this iteration, and advance $(M,S)$.
\item Cap each copy at $T$ iterations including acceptances. Settle any final pending state. Copies use
synchronized auxiliary and ordinary slots, with idle slots allowed. A fresh comparison batch selects
the best returned feasible pair across guesses and repetitions. Update the physical frame once.
\end{enumerate}

Return the projected final mean. Missing candidates use the chart fallback $(0,I)$. A failed physical
guard terminates the algorithm with output $0$. Valid entries are analyzed conditionally on the
actual preceding history.

\section{Geometry for one solve per doubling}\label{sec:2}

A single Gaussian law plays two roles. It represents a candidate distribution of near-minimizers and
supplies the coordinates for the next optimization problem. A loss of control in a thin direction would
make later batches unreliable. We show that a spectral constraint on each relative factor keeps the
physical frame invertible, while a correction supported on its largest eigenvalues preserves the lower
curvature needed for prediction.

\subsection{The extension and the Gaussian objective}\label{sec:2.1}

Two domain issues arise in smoothing. The Gaussian has unbounded support, and a raw value may
contain an arbitrarily large constant. The following perspective extension removes both difficulties
while preserving minimizers after radial projection.

Write $r_y=\max(1,\|y\|)$, $\pi y=y/r_y$ and
\[
 e(y)=r_y(2+f(\pi y)-f(0)),\quad
 \sigma=\mu=n^{-1},\qquad h(y)=\mathbb E e(y+\sigma Z)+\mu\|y\|^2/2 .
\]
The perspective $b(2+f(y/b)-f(0))$ is jointly convex on $b\ge r_y$ by weighting the base points in
proportion to their scaled masses. Increasing $b$ to $b'$ gains at least $b'-b$ in the multiplier and
loses at most $b\|y/b-y/b'\|\le b'-b$ from the argument. Partial minimization gives the convex function
$e$. It lies between $r_y$ and $3r_y$. For $r_y\le r_z$ use $r_y\|\pi y-\pi z\|\le\|y-z\|+r_z-r_y$ to
get Lipschitz constant 5. In particular
\[
 f(\pi y)-f_*\le e(y)-\min e,\qquad
 0\le\mathbb E e(y+\sigma Z)-e(y)\le5\sigma\sqrt d .
\]
Gaussian differentiation gives $\|\nabla^2 h\|\le6n$, $\|\nabla^3 h\|\le10n^2$ on unit directions. Keep
one bounded first directional difference quotient of $e$ and move the other derivatives to the
Gaussian. Their scores have first absolute moments bounded by $1/\sigma$ and $2/\sigma^2$ by the second
and fourth normal moments.

For inverse temperature $A$ put
\[
 \Phi_A(x,R)=A\mathbb E h(x+RW)-\log|\det R|,\qquad
 g_A=\Phi_A-\min\Phi_A
\]
with $R$ invertible. In the current frame $(x,R)$ let
\[
 F(y)=Ah(x+Ry),\quad \mathcal J(u,P)=\mathbb E F(u+PW),\quad
 J(u,P)=\mathcal J(u,P)-\log\det P,\quad P=P^\top\succ0 .
\]
These represent the law with frame $(x+Ru,RP)$. Every nonsingular Gaussian has such a representation by
taking the positive square root of its relative covariance. Right orthogonal factors preserve the law.
The objectives differ by a frame constant. Strict convexity from the quadratic, growth at infinity and
entropy divergence at singular factors give a unique optimum law.

Use coordinates at an unrestricted optimum. Stationarity gives the derivative of $\mathcal J$ at
$(0,I)$ as $(0,I)$. Its tangent implies
\[
 g_A\ge\Psi(P)=\operatorname{tr} P-d-\log\det P,\qquad
 \log\det P\le\sqrt{2dg_A}.
\]
The second bound sums the positive log eigenvalues using $e^t-1-t\ge t^2/2$ for $t\ge0$. At the same
law the gap after doubling is $2g_A+\log\det P$ minus the minimum of this expression over all laws. The
minimum is between $d(\log2-1)$ and 0 by minimizing $2(p-1-\log p)+\log p$ and testing the old optimum.
Also $g_A+\log\det P\ge-d$. Hence
\begin{equation*}
 g_{2A}\le 2g_A+\sqrt{2dg_A}+d(1-\log2),\qquad
 g_A\le g_{2A}+d.
  \tag{2}\label{eq:2}
\end{equation*}

Start at $A=n^{-3}$ with $(x,R)=(0,n^2 I)$, optimal for the quadratic and entropy alone. The other term
costs at most $n^{-3}[2+5(n^2+n^{-1})\sqrt d]<.001d$. Double through $A=n$. At gap $\le2d$ the physical
size obeys $\|x\|+\|R\|_F\le n^3$. Indeed comparison with $(0,I)$ costs at most $n[2+5(1+n^{-1})\sqrt
d+d/(2n)]<.01n^2$, and $\log p\le A\mu p^2/4+2\lambda$ by scalar maximization. Thus the square of the
size is at most $8n^4(.01n^2+2d+2d\lambda)<n^6$.

\subsection{Simultaneous entry invariants}\label{sec:2.2}

Write
\[
 \begin{gathered}
 c_0=1/16,\qquad C=1024D_0\sqrt\lambda,\qquad s=(16\sqrt\lambda)^{-1},\\
 \mathcal D=\{(u,P):\|u\|\le1280d\sqrt\lambda,\quad
 c_0 I\preceq P\preceq CI,\quad \|P\|_F^2\le80Cd\}.
 \end{gathered}
\]
The unscaled comparison point $(q,P_*)$ minimizes $J$ subject only to the spectral interval. We show it
lies in $\mathcal D$. Write $J_*=J(q,P_*)$. An accurate solve returns $(\hat u,\hat P)\in\mathcal D$
within $n^{-100}$ in objective of the box minimum. The next physical frame is $(x+R\hat u,R\hat P)$
using the old $R$ twice.

At each entry let $\Pi$ be the projector onto eigenvalues $\ge C/2$ of the preceding recorded factor,
initially zero. Define $\Gamma$ on that factor by a scalar ramp, zero through $C/2$, linear up to
$3C/4$, then one. Initially $\Gamma=0$. Put $g=\mathbb E\nabla F(W)$ and $M_0=\mathbb E\nabla^2 F(W)$.
On an accurate prefix the entering law has gap at most $d$, physical size at most $n^3$, $\|R^{-1}\|\le
n^2$, and
\begin{equation*}
 \|g\|\le 10/n,\qquad M_0+\Gamma\succeq (1-n^{-5})I,\qquad
 \operatorname{tr} M_0\le2.2d.
  \tag{3}\label{eq:3}
\end{equation*}
The first doubling has these properties by \eqref{eq:2} and the initial size and gap bounds. The quadratic contributes $2I$, and one Gaussian integration
by parts against the remaining gradient bounded by $10/n$ gives trace at most $10\sqrt d/n$ for that
part. With the physical guards the Hessian Frobenius norm of $F$, also after adding any unit PSD
quadratic, is $\le n^9$ and the third derivative bound is $n^{13}$. The value and gradient have bounds
$n^8(1+\|y\|^2)$ and $n^8(1+\|y\|)$ from the extension. On $\mathcal D$ we may use $n^{30}$ for the
absolute value, gradient norm and Hessian norm of $J$ by the chain rule, $\mathbb E\|W\|^2=d$ and
$P^{-1}\preceq16I$.

A bound on the physical size alone gives little information in a thin direction of $R$.
We instead control a relative size for \emph{every} comparison law. We use \eqref{eq:3} at the current entry, prove the size estimate and solve the
constrained problem, then establish \eqref{eq:3} for the next entry in \S\ref{sec:2.3}.
For any law of gap $g'$ represented by $(u,P)$ the claim is
\begin{equation*}
 W_*(u,P)=\operatorname{tr}P+s\|u\|\le40(d+g').
  \tag{4}\label{eq:4}
\end{equation*}
First bound $W_\Pi=\operatorname{tr}(\Pi P)+s\|\Pi u\|$. It vanishes at the first entry. Otherwise
represent the same law by $(u',Q')$ in the preceding frame. Then $u=\hat P^{-1}(u'-\hat u)$ and $P=\hat
P^{-1}Q'O$ for an orthogonal $O$. In an eigenbasis of $Q'$ each diagonal entry of $O\Pi\hat P^{-1}$ is
bounded in absolute value by $2/C$. By the preceding \eqref{eq:4}, the reverse inequality in
\eqref{eq:2} and the preceding output gap $\le d$,
\begin{equation*}
 W_\Pi\le (2/C)[W_*(u',Q')+s\|\hat u\|]\le (80/C)(g'+4d).
  \tag{5}\label{eq:5}
\end{equation*}

Take a unit $v$ along $u$, arbitrary at zero. For $0\le t\le s$, let $M_t=\mathbb E\nabla^2F(W+tv)$. On
$|v^\top W|\le10\sqrt\lambda$ the density ratio is between $1/2$ and $2$. On the complement use $n^9$
times the two tail probabilities, each $\le2\exp(-(10\sqrt\lambda-s)^2/2)$. Thus
\[
 M_0/2-n^{-20}I\preceq M_t\preceq2M_0+n^{-20}I,\qquad
 \operatorname{tr}M_t\le5d.
\]
The derivative of $\mathcal J$ at $(sv,I)$ is $(g+\int_0^s M_t v\,dt,M_s)$ by Gaussian integration by
parts. Its value there is at least $\mathcal J(0,I)+sg^\top v$. Use this tangent, $\Gamma\preceq\Pi$,
$\|\Pi u\|^2/\|u\|\le\|\Pi u\|$ for $u\ne0$, and $\log p\le p/4+\log4-1$.
Indeed the mean term in the tangent, after adding $sg^\top v$, is bounded below by
\[
 -\|g\|\|u\|+(.5-n^{-4})s\|u\|-\tfrac12s\|\Pi u\|-5ds^2 .
\]
For the factor term use
$\langle M_s,P-I\rangle\ge(.5-n^{-4})\operatorname{tr}P
-\tfrac12\operatorname{tr}(\Pi P)-5d$. After entropy and the small spectral errors,
\[
 g'\ge J(u,P)-J(0,I)\ge W_*(u,P)/5-W_\Pi/2-7d .
\]
Substituting \eqref{eq:5} proves \eqref{eq:4} since $5g'+35d+(200/C)(g'+4d)\le40(d+g')$.

The spectral optimum has gap $\le d$ by comparison with $(0,I)$. Now \eqref{eq:4} gives the mean radius
and $\|P_*\|_F^2\le C\operatorname{tr}P_*\le80Cd$. Interpolate from $(0,I)$ toward the unrestricted
optimum by fraction $15/16$, then clip eigenvalues above $C$. The floor is respected. The trace before
clipping is $\le40d$ by \eqref{eq:4}. Decreasing this covariance lowers the expectation by conditional
Jensen after adding independent Gaussian noise. The entropy loss is at most $40d/C$ by $\log(p/C)\le
p/C$. Thus an accurate output has
\[
 g_{\rm out}\le d/16+40d/C+n^{-100}<.08d .
\]
The next entry has gap $\le(.16+.4+1-\log2)d<d$ by \eqref{eq:2}.

\subsection{Transfer of stationarity}\label{sec:2.3}

At the spectral optimum the mean derivative vanishes. Write $\operatorname{sym} M=(M+M^\top)/2$ and
$L_*=\mathbb E\nabla^2 F(q+P_*W)$. The symmetric factor gradient is
$\operatorname{sym}(L_*P_*)-P_*^{-1}=Z_- - Z_+$, where the PSD parts are supported on floor and
ceiling, respectively. Indeed $P_*$ minimizes this linear functional on the interval. In an eigenbasis
of the functional every positive direction must attain the floor and every negative direction the
ceiling. A PSD constraint tight on a unit vector annihilates it after shifting by the corresponding
endpoint. In a $P_*$ basis multiply entries by $2p_i p_j/(p_i+p_j)$ to get
\[
 P_*L_*P_*=I+E_- - E_+,\quad E_-=c_0 Z_-,\quad E_+=CZ_+\preceq\Pi_+,
 \quad 15\operatorname{tr}E_-+(1-1/C)\operatorname{tr}E_+\le d.
\]
Here $\Pi_+$ projects onto the ideal ceiling. The last inequality is the tangent of $J$ tested at
$(0,I)$, and the upper bound on $E_+$ uses positivity. Thus $P_*L_*P_*\succeq I-\Pi_+$. The physical
Hessian multiplied by $A$ is bounded by $6n^2I$. Apply these inequalities to $z=(RP_*)^{-1}y$ to get
$\|(I-\Pi_+)z\|\le\sqrt6\,n\|y\|$. The other component is bounded by $\|R^{-1}\|\|y\|/C$.

The strong convexity modulus in the product metric is at least $A\mu/\|R^{-1}\|^2\ge n^{-8}$. Thus the
recorded pair is within $\delta=n^{-45}$ of the ideal pair and the inverse factor changes by
$\le256\delta$. In particular $\|(R\hat P)^{-1}\|\le\sqrt6\,n+n^2/C+256\delta n^2<n^2$. The size bound
applies also to the output.

On the spectral subspace of $\hat P$ below $3C/4$, the projection of any ideal ceiling vector has norm
at most $4\delta/C$ times its length, by applying $C I-\hat P$ to that vector. If $P_h$ denotes the
recorded projection at or above $3C/4$, then $\|\Pi_+y\|\le\|P_h y\|+(4\delta/C)\|y\|$ by taking
adjoints. Squaring gives $I-E_++\Gamma_{\rm new}\succeq(1-10\delta/C)I$.

After doubling, the ideal gradient and matrix are $0$ and $2P_*L_*P_*$. Transferring the arguments
costs at most $\delta(1+\|W\|)$ in distance. The matrix error is bounded by $2C^2 n^{13}\delta(1+\sqrt
d)+4Cn^9\delta$, and the gradient error by $2Cn^9\delta(1+\sqrt d)+2\delta n^8(1+\|q\|+\|P_*\|_F)$.
Both are below $n^{-10}$. The trace bound follows from $2(1+1/15)<2.2$ and the spectral lower bound
follows since $I-E_+\succeq0$. This proves \eqref{eq:3} and completes the induction.

For auxiliary measurements alone define
\[
 F^\sharp(y)=F(y)+y^\top\Gamma y/2,\qquad g_f=\nabla F^\sharp,\qquad
 H_f=\nabla^2 F^\sharp,\qquad H_0=\mathbb E H_f(W).
\]
Equations \eqref{eq:3}--\eqref{eq:5} give $\|\Pi q\|\le400d/(Cs)\le6.25\sqrt d$ and $\log\det P_*\le
d\log80$ by the arithmetic-geometric mean inequality. Jensen and $J_*\le J(0,I)$ yield
\begin{equation*}
 H_0\succeq I/2,\quad \operatorname{tr}H_0\le4d,\quad
 F^\sharp(q)-\mathbb E F^\sharp(W)\le(\log80+6.25^2/2)d<24d .
  \tag{6}\label{eq:6}
\end{equation*}
The target and ordinary minimizations always use the uncorrected objective.

\section{Turning a failed local solve into a cut}\label{sec:3}

Within one doubling the objective is fixed. We mix the current pair with a prediction of its
constrained optimum. If this fails to decrease the objective at the prescribed rate, convexity excludes
a whole ball of predictions. The normalization below makes that ball have constant radius, independent
of the physical frame.

Let $\mathsf L(X,Y)=(H_xX,HY)$, $K_0=\mathsf L^{-1}\mathcal D$, $z_*=(X_*,Y_*)=\mathsf L^{-1}(q,P_*)$.
In particular
\[
 \|z_*\|\le n^3,\qquad \|Y_*\|_F^2\le80Cd/H^2.
\]
In chart coordinates use the norm $\|(u,P)\|_{\rm loc}^2=\|u\|^2/\lambda+\|P\|_F^2$. Thus $\|\mathsf L
z\|_{\rm loc}=H\|z\|$. Try upper endpoints on a grid of spacing $n^{-500}$ over $[-n^{40},n^{40}]$. Fix
one with $J_*\le b\le J_*+n^{-500}$.

Write $z_c\in\mathcal D$ for the current unscaled pair. A price vector $c$ and a feasible prediction
$m\in K_0$ have been computed. Form
\[
 y=(1-\theta)z_c+\theta\mathsf Lm .
\]
Obtain one batch centered at $y$ together with a value batch at $z_c$. Minimize $J$ on $\mathcal
D\cap\{z:\|z-y\|_{\rm loc}\le r\}$ to objective error $n^{-1200}$. Write $z$ for this feasible answer.
Section~\ref{sec:7} gives value and gradient errors at most $n^{-2000}$ throughout the local region.
Accept $z$ if
\[
 \widehat J(z)\le (1-\theta)\widehat J(z_c)+\theta b+n^{-400}.
\]
For this guess and on accurate measurements, the new gap is at most
$(1-\theta)(J(z_c)-J_*)+\theta n^{-500}+n^{-400}+2n^{-2000}$.
After $N_{\rm acc}$ acceptances the gap from $J_*$ is at most $d
e^{-1024\lambda}+n^{-500}+(n^{-400}+2n^{-2000})/\theta<n^{-350}$. Here $\theta>n^{-4}$ and the starting
gap is at most $d$.

The cut must still be informative when the local optimum is on the boundary of $\mathcal D$.
We separate the prediction from a set of feasible alternatives, so a normal to the box cannot
by itself count as progress.

Test the reported gradient norm against $n^{40}$ before any projected step and before using a
separating direction. Abort on excess. On rejection keep $z_c$. With $\hat g=\widehat{\nabla J}(z)$,
form a closed convex set in normalized coordinates.
\begin{equation*}
 \mathcal C=\{z_0\in K_0:
 \hat g^\top[(1-\theta)z_c+\theta\mathsf L z_0-z]\le-n^{-400}/3\}.
  \tag{7}\label{eq:7}
\end{equation*}
Convexity and rejection put $z_*$ in this halfspace with slack at least $n^{-400}/3$. Every local
feasible $z'$ satisfies $\hat g^\top(z'-z)\ge -n^{-500}$ by Taylor testing the segment at fraction
$n^{-600}$, using the $n^{30}$ Hessian bound and diameter below $n^4$. Any $z_0\in K_0$ with
$\|z_0-m\|\le3$ would put the mixture in that local ball, contrary to \eqref{eq:7} if $z_0\in\mathcal
C$. Therefore the exact projection of $m$ on $\mathcal C$ is at distance $>3$. The unit vector toward
it pairs to at least 3 with every displacement to $\mathcal C$, by differentiating the squared distance
on feasible segments. Compute the projection to distance $n^{-100}$ and verify feasibility and distance
$\ge2.5$ from $m$ before normalizing, aborting otherwise. Round the normalized direction inward to
total error $\le n^{-80}$. Since the diameter is below $n^4$, the recorded direction $e_j$ satisfies
\[
 \|e_j\|\le1,\qquad s_j(z)=e_j^\top(z-m),\qquad s_j(z_*)\ge2 .
\]
Append the constraint $s_j\ge1$ only to the prediction problem. Every such constraint has slack at
least 1 at the same point. The local solve itself always uses the original box. Inconsistent guesses
may abort on a failed feasibility or arithmetic guard.

\section{Two minimizations per cut}\label{sec:4}

A cut rules out a ball around the prediction, but the target may have a large mean coordinate.
Charging the squared norm of that mean would lose the desired depth. We charge only the factor
quadratically. For the mean, each cut contributes a linear form that can later be canceled in
conditional expectation.

Index by cuts and write $m_j$ for the prediction that failed. Call $c_j$ a price because it
is subtracted from the unknown target in the pairing below. It may be any recorded mean vector
of norm at most $n^{1500}$ fixed before the corresponding prediction. For every prefix of
$j\le T$ cuts we prove
\begin{equation*}
 \frac{j}{2}\le 1+\beta\left(\frac{\|Y_*\|_F^2}{2}
                     +\sum_{i\le j}v_i^\top(X_*-c_i)\right).
  \tag{8}\label{eq:8}
\end{equation*}
This is the prefix hypothesis in Lemma~\ref{lem:account}. A single cut can have a negative pairing.

\subsection{The update}\label{sec:4.1}

Initialize $D=I$ on the mean space, $K=K_0$. Each old cut has a fixed $a_i\ge1$ and an accumulated
$t_i\ge0$. Here $x_+=\max(x,0)$. Set
\[
 \phi_i(s,t)=\frac{[(4a_i-s)_+^2-t]_+}{16a_i^2},\quad
 A_j(z)=\frac{\beta}2\|Y\|_F^2+\frac{n^{-10}}2\|X\|^2+
 \beta\sum_{i<j}v_i^\top(X-c_i)+\sum_{i<j}\phi_i(s_i(z),t_i).
\]
At each parent the auxiliary measurements of \S\ref{sec:5} give a symmetric rational matrix $\widehat
G\succeq I/8$ on passing the guard. Define
\[
 K_j=(D+\widehat G^{-1})^{-1},\qquad D^{-1}/9\preceq K_j\preceq D^{-1}.
\]
Here $D\succeq I$ throughout. These inequalities follow by inversion from $D\preceq D+\widehat
G^{-1}\preceq9D$. Both problems at this cut use the \emph{same} $K_j$ from before the cut. To avoid
confusion, $K$ denotes the current feasible set and $K_j$ a matrix. For $\ell=u^\top K_j u$,
$b_u=\sqrt{1+\ell}$ set
\begin{equation*}
 h_j(u)=b_u-1-\log((1+b_u)/2),\qquad
 \nabla h_j(u)=K_j u/(1+b_u).
  \tag{9}\label{eq:9}
\end{equation*}
In whitened coordinates the tangential and radial Hessian eigenvalues are $1/(1+b_u)$ and
$1/[b_u(1+b_u)]$. Thus it is convex with gradient norm and Lipschitz constant at most one since
$K_j\preceq I$.

Predict by minimizing $A_j(z)+\beta h_j(X-c_j)$ over $K$. Given a cut at its recorded minimizer $m$,
put $K'=K\cap\{s_j\ge1\}$. Minimize the same objective on $K'$ with two changes.

\begin{itemize}
\setlength{\itemsep}{.25em}
\item For each old cut put $r_i=4a_i-s_i(m)$ and $x_i=s_i(z)-s_i(m)$. Replace its term by zero when
$r_i\le0$. Otherwise put $b_i=(r_i^2-t_i)/(2r_i)$ and use
\[
 \frac{[(r_i-x_i)_+^2-(r_i-b_i)^2]_+}{16a_i^2}.
\]
\item Add $-(3/8)\log s_j(z)$.
\end{itemize}

These are convex functions. One can check $2r_i x_i<r_i^2-t_i$ before evaluating an active branch.
Write $z'$ for the result, $p_j=z'-m$, $u_0=m_X-c_j$ and $u=z'_X-c_j$. Set
\[
 v_j=\nabla h_j(u),\quad D_+=D+2u_0u_0^\top+2uu^\top,\quad
 a_j=s_j(z'),\quad t_j=0.
\]
Here and in \eqref{eq:8} we store the rational arguments defining $v_j$ in \eqref{eq:9}.
Every identity uses the exact algebraic vector. We round its numerical evaluations and the
state increment $w$ separately.
Increase every old $t_i$ by $(e_i^\top p_j)^2$. Store $D_+$ and $K'$. The two endpoints of $p_j$ belong
to the same iteration.

\subsection{Why the cost is logarithmic at both endpoints}\label{sec:4.2}

\begin{lemma}[Update at an exact second minimizer]\label{lem:frozen}
With the recorded prediction fixed, an exact minimizer of the second problem also
minimizes $A_{j+1}$ on $K'$ when the updates are made at that minimizer.
\end{lemma}
\begin{proof}
Freeze the updated $t_i$ at the second minimizer. At $x=x_i(z')$ the
old frozen term is active when $(r_i-x)_+^2>t_i+x^2$. For $r_i>0$ this is exactly $x<b_i$ since $b_i\le
r_i/2$. Its slope with the new $t_i$ held fixed is $-2(r_i-x)/(16a_i^2)$ there. At equality the
subgradient interval also agrees with the replacement. When $r_i\le0$ the frozen term has zero among
its subgradients. The new slack term has slope $-3/(8a_j)$ and the smooth penalty contributes $\beta
v_j$. Thus every feasible directional derivative of the updated objective is at least the corresponding
derivative of the minimized second objective. This proves the assertion, including ties.
\end{proof}
The second problem is arranged precisely for this identity. Directly inserting
$t_i+x_i^2$ in the first objective would differentiate the new squared displacement,
whereas the next prediction holds that displacement fixed.

For the moment use exact minimizers for both problems. For any slope $b$ in the subdifferential in $s$,
\begin{equation*}
 \phi_i(s+x,t+x^2)\ge\phi_i(s,t)+bx .
  \tag{10}\label{eq:10}
\end{equation*}
On the active quadratic branch expand until $x$ reaches $4a_i-s$. Beyond this point the right side is
nonpositive. The zero branch and convex combinations prove the rest. The new term contributes $9/16$.
Use \eqref{eq:10} in the direction $p_j$ together with the first minimizer's nonnegative directional
derivative, keeping the factor quadratic remainder. With the respective feasible sets,
\[
 \min A_{j+1}-\min A_j\ \ge\
 9/16+\beta\|(p_j)_Y\|_F^2/2+
 \beta[\nabla h_j(u)^\top u-\nabla h_j(u_0)^\top(u-u_0)] .
\]
Convexity bounds the bracket below by
\[
 h_j(u_0)+\nabla h_j(u)^\top u-h_j(u)
 =h_j(u_0)+\log((1+b_u)/2).
\]
For $b\ge1$, $b-1\ge2\log((1+b)/2)$. The arithmetic-geometric mean inequality gives
$\log((1+\sqrt{1+\ell})/2)\ge\tfrac14\log(1+\ell)$. For $x$ equal to $u$ or $u_0$, concavity of $\log$
and the metric comparison give
\[
 \tfrac14\log(1+x^\top K_j x)\ge\tfrac1{72}\log(1+2x^\top D^{-1}x).
\]
The change in $\log\det D$ is at most the sum of the two logarithms on the right before dividing by 72.
Indeed each rank-one addition contributes $\log(1+2x^\top D_{\rm before}^{-1}x)$ by factoring out the
old square root and diagonalizing a rank-one matrix. The second inverse only decreases. Thus
$\beta/72>18$ pays at least $18\Delta\log\det D$. The covariance estimate will come from \S\ref{sec:5.3}.

\subsection{Upper comparison and numerical slack}\label{sec:4.3}

At a prefix end $t_i=\sum_{h>i}(e_i^\top p_h)^2$, $e_i^\top p_i=a_i$. On the feasible set $\phi_i\le1$.
If it is positive then $t_i<16a_i^2$. In reverse order, inverse Cauchy--Schwarz gives
\[
 p_i^\top(I+\sum_{h>i}p_hp_h^\top)^{-1}p_i\ge a_i^2/(1+t_i)\ge1/17
\]
for each such term. Since $18\log(1+1/17)>1$, their sum is at most $18\log\det(I+\sum p_ip_i^\top)$. By
a block Schur complement this is at most
\[
 18\log\det D_{\rm end}+18\sum_i\|(p_i)_Y\|_F^2 .
\]
Indeed $(p_i)_X=u-u_0$, so the mean block is bounded by $D_{\rm end}$, and $\log(1+t)\le t$ pays the
other block. Compare the lower bound summed from a nonnegative initial minimum to the final objective
at $z_*$. These determinant and factor terms cancel in the required direction, and
$n^{-10}\|X_*\|^2/2<1$.

For finite computations take both answers feasible within $\delta=n^{-10000}$ of their own exact
minimizers. Objective error $n^{-21000}$ suffices by $n^{-10}$ strong convexity. Define the second
problem at the \emph{recorded} $m$. Use exact rational $D,a_i,t_i$ on recorded data and keep each $v_i$
defined by \eqref{eq:9} on these data, evaluating its square root as needed. The determinant bounds use
the recorded metric, with no perturbation of the minimizers between different metrics.

Here are explicit perturbation bounds. All feasible points have norm below $n^4$, $a_i\in[1,4n^4]$,
$t_i\le n^{15}$, and the actual slack functions on the base are $n^{50}$-Lipschitz in arguments and
stored parameters on these ranges by their formulas. The replacement slopes on the base are bounded by
$n^{30}$ even at a very small $r_i$, since only the active quadratic has nonzero slope. Moving the
exact second minimizer by $\delta$ changes $v_j$ by at most $\delta$ and the updated objective
uniformly by at most $n^{1600}\delta$ including the price constant and all old terms. Its value at the
recorded point therefore exceeds the updated minimum by at most $3n^{1600}\delta$. For the first
optimality inequality let $\bar m$ be the exact first minimizer and use $\bar p=z'-\bar m$ with the
recorded $z'$. Both endpoints lie in the old feasible set. Apply \eqref{eq:10} at $\bar m$ in the
direction $\bar p$ with the temporary increment $(e_i^\top\bar p)^2$. This avoids comparing
subgradients across a change of branch. Since $\|\bar p-p_j\|\le\delta$, replacing each temporary
increment by $(e_i^\top p_j)^2$ changes it by at most $4n^4\delta$. The change in the summed slack
bounds is at most $n^{80}\delta$. Replacing $u_0$ and the factor displacement in the lower bound costs
at most $n^{80}\delta$ by \eqref{eq:9}. Thus $9/16$ still leaves $1/2$ per cut. This proves
\eqref{eq:8} for the implemented procedure without any stability assumption on the active branches.

\section{The Gaussian experiment for a fixed objective}\label{sec:5}

We need to control $\sum_j v_j^\top(X_*-c_j)$, although $X_*$ is unknown and $c_j$
must be chosen before $v_j$. The construction below separates these two difficulties.
If a nonnegative potential has derivative $b-\eta Gq$ in an auxiliary mean $M$, with
$b,G$ observable and $q=H_x X_*$, then the direction $G^{-1}v_j/B$ gives
\[
 \frac{1}{B L_0}v_j^\top G^{-1}(b-\eta Gq)
 =-\frac{\eta H_x}{B L_0}v_j^\top
       \left(X_*-\frac{G^{-1}b}{\eta H_x}\right).
\]
Thus a price fixed before the cut will work if we can realize this derivative as an expected
increment. We use a tangent inequality to produce $q$, interpolation to protect the smallest
eigenvalue of $G$, and a trace bound to keep enough covariance for each successive increment.
The last two corrections contribute only observable terms to $b$.

The auxiliary state changes only on cuts. At the root $M=0,S=0$. For $0\le t\le1$ define
\[
 C_t=I-t^2 S,\quad
 \mathcal A_t h=\mathbb E h(tM+C_t^{1/2}Z),\qquad
 \mathcal U_t h(v)=\mathbb E h(tv+\sqrt{1-t^2}\,Z).
\]
The invariant is $0\preceq S\preceq I/2$. In particular $C_1^{-1/2}$ is bounded. A Gaussian sum gives
$\mathcal A_1\mathcal U_t=\mathcal A_t$.

\subsection{Signed interpolation, positive curvature and the tangent}\label{sec:5.1}

For $i=1,\ldots,N$ put
\[
 \tau_i=\rho i^2/N^2,\quad
 l_i=\prod_{j\ne i}\frac{j^2}{j^2-i^2}
 =(-1)^{i-1}\frac{2(N!)^2}{(N-i)!(N+i)!},\quad
 b_i=|l_i|,\quad \gamma_i=b_i/(4i^2).
\]
These are new indices unrelated to the cuts. Factor $j^2-i^2$ to obtain the formula. Lagrange
interpolation gives $\sum l_i p(\tau_i)=p(0)$ for degree $<N$, by matching at $N$ distinct nodes. Also
$b_i\le2$, $\sum\gamma_i\le1$ by $\sum_{i\ge1}i^{-2}\le2$, and $\gamma_i\tau_i=\eta b_i$.

Let
\begin{equation*}
 G=\sum_i b_i\mathcal A_{\tau_i}H_f,\quad
 R_f(v)=H_0-\sum_i l_i\mathcal U_{\tau_i}H_f(v),\quad
 \psi(v)=\|R_f(v)\|_F^2,\quad \mathcal E=\mathcal A_1\psi .
  \tag{11}\label{eq:11}
\end{equation*}
$G$ is PSD. At every state and unit $x$, positivity and Cauchy--Schwarz give
\begin{equation*}
 1/2\le x^\top H_0x\le x^\top Gx+\sqrt{\mathcal E}.
  \tag{12}\label{eq:12}
\end{equation*}
In particular if an estimate of the smallest eigenvalue with error $\le1/32$ is below $1/4$, then
$\mathcal E>1/32$. Otherwise $G\succeq I/8$.

The uniform bound is $\|\psi\|_\infty\le n^{22}$. At the root
\begin{equation*}
 \mathcal E_{\rm root}\le (2N)^2\rho^{2N} n^{18}<n^{-1000}.
  \tag{13}\label{eq:13}
\end{equation*}
Here are details of the analytic cancellation. Expand $\exp(z^\top v-\|z\|^2/2)$ in monomials
$z^\alpha/\sqrt{\alpha!}$ for real $z$. Its coefficient functions are orthonormal for standard Gaussian
measure since the integral of the product of two generating functions is $\exp(z^\top z')$. They span
all polynomials by their leading terms. For completeness, a square-integrable function orthogonal to
them has zero Gaussian-weighted exponential transform by its power series, justified on complex compact
sets by Cauchy--Schwarz against Gaussian exponential moments. Evaluating on imaginary arguments gives
the zero Fourier transform of an integrable density. Convolution with every centered Gaussian is then
zero by the explicit Gaussian Fourier integral and Fubini. Testing against continuous compactly
supported functions and taking the variance to zero proves the density vanishes. Averaging the
generating function by $\mathcal U_t$ replaces $z$ by $tz$, so degree $j$ receives multiplier $t^j$.
The constant cancels in \eqref{eq:11}, degrees 1 through $N-1$ vanish, and all remaining multipliers
have magnitude at most $2N\rho^N$. Sum squares over matrix entries and use $\|H_f\|_F\le n^9$ to get
\eqref{eq:13}. No coefficients are computed.

Write $d_f(y)=g_f(y)^\top y-F^\sharp(y)$. Define the tangent potential using the unknown $q$ only for
analysis.
\[
 \mathcal L=\sum_i\gamma_i[F^\sharp(q)+\mathcal A_{\tau_i}(d_f-g_f^\top q)],
 \qquad
 b_0=\sum_i\gamma_i\tau_i\,\mathcal A_{\tau_i}[H_f(y)y].
\]
Each bracket is nonnegative by convexity. At the root, $\mathbb E d_f(W)=\operatorname{tr}H_0-\mathbb E
F^\sharp(W)$ by integration by parts. Equations \eqref{eq:3}, \eqref{eq:6} and
$\|q\|\le1280d\sqrt\lambda$ give $\mathcal L_{\rm root}\le29d$. Differentiating at fixed $S$ gives
\begin{equation*}
 \nabla_M\mathcal L=b_0-\eta Gq,\qquad
 b_E:=\nabla_M\mathcal E=\mathbb E[C_1^{-1/2} Z\,\psi(M+C_1^{1/2}Z)] .
  \tag{14}\label{eq:14}
\end{equation*}
The first identity uses $\nabla d_f(y)=H_f(y)y$. The second differentiates the outer Gaussian density.
Section~\ref{sec:7} estimates $b_0,b_E,G$ and $\nabla_M G$ without $q$.

\subsection{The scalar law and restoration of the covariance}\label{sec:5.2}

A mean step alone would leave a second-order error at each cut. We remove it by transferring
a rank-one part of the inner Gaussian covariance to the random mean. The centered part of the
transfer leaves the law unchanged. A linear tilt then produces just the derivative required
above.

Given $w$ with $\|w\|\le9/B$ and $S+ww^\top\preceq I/2$, set $M'=M+wz$, $S'=S+ww^\top$.
First consider the \emph{signed} density $(1+z/L_0)\varphi(z)$, with $\varphi$ the standard normal
density. For a fixed integrand of polynomial growth let $A=\mathcal A_t h$ and let $A'$
be the same average at the child. Then
\begin{equation*}
 \int (A'-A)(1+z/L_0)\varphi(z)\,dz=L_0^{-1} w^\top\nabla_M A .
  \tag{15}\label{eq:15}
\end{equation*}
In fact $t^2ww^\top+C'_t=C_t$. For the term containing $z$ integrate by parts in that
scalar and differentiate the restored expectation in $M$. This works also at $t=1$ with the
fixed integrand $\psi$. The identity is conditional on the current state and does not require
the biased path to have Gaussian marginals.

To sample a genuine probability law use $m=4096\nu^2$ nodes, $L_0=4\sqrt m$. Let $J_m$ have zero
diagonal and consecutive symmetric off-diagonals $\sqrt{1},\ldots,\sqrt{m-1}$. Let $(z_i,p_i)$ be its
eigenvalues and the squared first coordinates of their unit eigenvectors. They satisfy $|z_i|\le2\sqrt
m$ by the row sums, $\sum p_i=1$, and
\[
                  \sum_i p_i z_i^j=\mathbb E Z^j\qquad(0\le j\le2m-1).
\]
Indeed the generating functions in \S\ref{sec:5.1} in one variable give an orthonormal basis of
polynomials $h_i$. Differentiating the generating function shows that multiplication by $z$ has entries
$\sqrt{i+1}$ between levels $i,i+1$. The normal moment counts weighted walks from level zero back to
zero. A walk visiting level $m$ needs at least $2m$ steps. The stated moments are consequently
$(J_m^j)_{11}$ by the spectral theorem. The algorithm samples the nodes with masses $p_i(1+z_i/L_0)$,
all positive and summing to one. Indeed the first coordinate of an eigenvector cannot vanish by the
three-term recurrence, and $1+z_i/L_0\ge1/2$. This agrees with the signed law on polynomials through
degree $2m-2$.

\noindent\textbf{Why this many moments suffice.}\enspace We need the drift only for the scalar functions $A'(z)$ in \eqref{eq:15}, including their fixed linear
combinations with old matrix coefficients. By the bounds of \S\S\ref{sec:2}, \ref{sec:5.1} and \ref{sec:7.4}, the $L^2$
norm of the inner integrand under its child Gaussian at $z$ is bounded by $n^{800}(1+|z|^4)$, including
weights. For example $\|M\|\le n^6$, $\|q\|<n^3$, $\|H_f\|_F\le n^9$, $\psi\le n^{22}$, and the tangent
has at most quadratic growth. The old matrix coefficient has norm below $n^{470}$. These bounds hold
along the whole scalar line before any child guard. Differentiating $m$ times along the mean of this
Gaussian multiplies its density by a univariate monic Hermite polynomial with $L^2$ norm $\sqrt{m!}$
and the $m$-th power of the whitened speed. This follows by the density ratio generating function in
\S\ref{sec:5.1}. The speed is at most $\sqrt2\|w\|$. Thus Taylor's remainder after degree $m-1$ is
bounded by
\[
 n^{800}(1+|z|^4)\frac{(\sqrt2\|w\||z|)^m}{\sqrt{m!}}.
\]
For both the positive law and the absolute signed measure the integral of $(1+|z|^4)|z|^m$ is at most
$n^{10}(4\sqrt m)^m$. For the discrete law use its support. For the other use $|1+z/L_0|\le1+|z|$ and
$\|Z\|_p\le\sqrt p$ at the next even moment above $m+5$, from the Gaussian moment recurrence. Here
$m\ge 8$ and $m\le1024\lambda$. By $m!\ge(m/e)^m$ (integrate $\log x$), the sum of the two errors is at
most
\[
 2n^{810}\left(4\sqrt{2e}\,\frac9B\right)^m
 \le 2n^{810}(32\sqrt\lambda)^{-m}<n^{-1100},
\]
since $m\lfloor\log_2\lambda\rfloor\ge4096\lambda$. This is the reason for the smaller $L_0$. Matching
moments of the raw signed law to all orders would be impossible. Section~\ref{sec:7.4} implements the
finite rule by private bits.

\subsection{Paying for a covariance column with one inverse difference}\label{sec:5.3}

For intuition, suppose $G$ were known and fixed. A sum of inverse differences
$D^{-1}-D_+^{-1}$ would telescope. Here the curvature changes with the scalar draw, so even
conjugating each difference by the current inverse spoils this cancellation. We shift before
inverting. This gives the same column in the rank-one estimate and in a first-order expansion
whose positive remainder pays for the curvature change.

Set $R_0=D^{-1}$ and $R_1=D_+^{-1}$ as in \S\ref{sec:1}. Both act in the mean coordinates. At
a usable parent put
\[
 \begin{gathered}
 U=G^{-1},\qquad V=(G+R_0)^{-1},\qquad \zeta=2^{-10},\qquad \xi=\zeta/32,\\
 A_e=\xi B^2 S-\zeta V,\qquad P_e=\exp(A_e).
 \end{gathered}
\]
At the parent the scalar used in the accounting is $\mathcal M=\operatorname{tr}P_e$. Until the child
has passed its curvature test use instead the \emph{affine} child value
\begin{equation*}
 \mathcal M_{\rm lin}'=\operatorname{tr}P_e+\langle Q,G'-G\rangle,
 \qquad Q=\zeta V P_e V .
  \tag{16}\label{eq:16}
\end{equation*}
Here $G'$ is the true new Gaussian average. Even a bad child has $G'\succeq0$ and $VGV\preceq
V\preceq8I$, so this scalar is at least $(1-8\zeta)\operatorname{tr}P_e$. The price uses $Q$ at the
parent. The updated $D_+$ and the prospective direction are both unknown when computing it.

\begin{lemma}[One covariance update]\label{lem:column}
At a parent passing the tests on accurate data, form the analytic column $z$ below with the measured
denominator. If the child also passes the curvature test on accurate data,
the change $B^2(S'-S)=zz^\top$ gives
$\operatorname{tr}\exp(\xi B^2 S'-\zeta V')\le\mathcal M_{\rm lin}'$,
where $V'=(G'+R_1)^{-1}$. If the child test fails, the affine value is still
nonnegative. With the recorded column, $n^{-100}$ added to the affine
value suffices.
\end{lemma}
\begin{proof}
\textbf{Column estimate.}\enspace Let $u=z'_X-c_j$ be the second displacement from \S\ref{sec:4}. The denominator $a_u=1+\sqrt{1+u^\top
K_j u}$ is computed with the \emph{measured} metric in both columns. With $v_j=K_j u/a_u$ and $\widehat
V=(\widehat G+R_0)^{-1}$, compare
\[
 \underbrace{z=\frac{V R_0u}{a_u}}_{\text{true inverse, for analysis}}
 \qquad\qquad
 \underbrace{\widehat z=\frac{\widehat V R_0u}{a_u}
              =\widehat G^{-1}v_j}_{\text{measured inverse, before rounding}}.
\]
Thus the analytic column keeps the actual displacement and denominator. When $\widehat G=G$, both
columns equal $Uv_j$. The recorded update is a rounding of $\widehat z/B$. Set
\[
 W=zz^\top,\qquad L_D=V(R_0-R_1)V .
\]
Direct multiplication gives
\[
 (D+G^{-1})^{-1}=G V R_0,\qquad
 R_0-R_1\succeq\frac{R_0uu^\top R_0}{1+u^\top R_0u}.
\]
The latter follows by deleting the first endpoint update and reducing $2uu^\top$ to $uu^\top$ before
inversion, then multiplying out the rank-one inverse formula. Inversion reverses positive definite
order by conjugating and diagonalizing. As $R_0/9\preceq K_j\preceq R_0$, this proves
\begin{equation*}
 W\preceq 9L_D,\qquad L_D\preceq V R_0 V\preceq V\preceq8I.
  \tag{17}\label{eq:17}
\end{equation*}
In particular $\|z\|<9$. This uses the parallel sum of $G$ and $R_0$ without an eigenspace comparison
for the noisy denominator. The corresponding estimate with $v_j$ built from $R_0$ alone would need a
generally invalid comparison of two rank-one matrices with different ranges.

\noindent\textbf{Settlement.}\enspace
The new curvature is unknown until the next auxiliary slot. To replace the affine value
\eqref{eq:16} by the trace at a usable child, put $V'=(G'+R_1)^{-1}$ and $E=V'-V$.
Expanding $(V'-V)(G'+R_1)(V'-V)$ in that order yields
\[
 E+V(G'-G)V=L_D+E(G'+R_1)E\succeq L_D+E^2/8 .
\]
Neither inverse commutes in general with the other one. With $X=\xi W-\zeta E$ we have
$\|X\|\le72\xi+8\zeta<1/8$, since $0\preceq V,V'\preceq8I$. Also $(A-B)^2\preceq2A^2+2B^2$ by
positivity of $(A+B)^2$. Therefore
\begin{equation*}
 \begin{aligned}
 X+X^2 &\preceq (\xi+144\xi^2)W-\zeta E+2\zeta^2 E^2\\
 &\preceq \zeta V(G'-G)V .
 \end{aligned}
  \tag{18}\label{eq:18}
\end{equation*}
Indeed $9(\xi+144\xi^2)<\zeta$ and $2\zeta^2<\zeta/8$. Equation \eqref{eq:18} charges the new column as
soon as the prediction data change.

\noindent\textbf{Trace estimate.}\enspace For symmetric $A,\Xi$ with $\|\Xi\|\le1/8$,
\[
 \operatorname{tr} e^{A+\Xi}\le\operatorname{tr}e^A+
 \operatorname{tr}(e^A \Xi)+\operatorname{tr}(e^A \Xi^2).
\]
Indeed the derivative of the exponential at $B$ in direction $Y$ is $\int_0^1 e^{(1-r)B}Y e^{rB}\,dr$,
by expanding the exponential and integrating powers. Pairing this derivative with $X$ defines a
positive symmetric bilinear form on symmetric matrices. In an eigenbasis of $B$ the coefficient on
entry $ij$ is $\int_0^1 e^{(1-r)b_i+rb_j}dr\le(e^{b_i}+e^{b_j})/2$. Hence the quadratic form at $X$ is
bounded by $\operatorname{tr}(e^B X^2)$.

Along $B=A+t\Xi$ let $g(t)=\operatorname{tr}(e^B \Xi^2)$. By Cauchy--Schwarz for this form,
$|g'|\le\sqrt{g\operatorname{tr}(e^B \Xi^4)}\le\|\Xi\|g$. The second derivative of
$\operatorname{tr}e^B$ is at most $g(t)\le e^{1/8}g(0)$ on $[0,1]$. Integrate twice and use
$e^{1/8}/2<1$.

Use this estimate with the symmetric increment $X$ in \eqref{eq:18} at $A_e$. Then
\[
 \operatorname{tr}\exp(A_e+X)\le\operatorname{tr}P_e+\zeta\langle V P_e V,G'-G\rangle
 =\mathcal M_{\rm lin}' .
\]
In particular the new trace can replace the affine scalar without increasing it in exact arithmetic.

\noindent\textbf{Rounding and test order.}\enspace Record $w$ within $n^{-4000}$ of $\widehat z/B$, evaluating $v_j$ from the stored data. The displayed
expression for $\widehat z$ follows by the same parallel sum identity with $\widehat G$. When
$\|\widehat G-G\|\le n^{-11000}$ and both inverses are guarded by 8, the error $\|\widehat z-z\|$ is at
most $192n^{-11000}$, since $\|R_0u\|/(1+\sqrt{1+u^\top K_j u})\le3$. This follows from $\widehat
V-V=\widehat V(G-\widehat G)V$. Also $\|\widehat G^{-1}-U\|\le64n^{-11000}$ and $\|v_j\|\le1$. Thus
$\|Bw-z\|<n^{-3900}$ for the trace and $\|w-Uv_j/B\|<n^{-3000}$ for the drift.

Use the \emph{actual} sums $S=\sum ww^\top$, $M=\sum w z_{\rm coin}$ throughout. Replacing $W$ by
$B^2ww^\top$ in the exponential changes its argument by norm below $n^{-3800}$.

At every auxiliary slot first test the lower guard. On failure leave \eqref{eq:16} in place. On a pass
settle the trace and stop the copy if $\|S\|\ge1/4$. This last test is exact on stored data. Through
any proposed draw from an active parent, $\|S+ww^\top\|\le1/4+81/B^2<1/2$. Explicitly verify this and
$\|w\|\le9/B$ before drawing. For an active parent, \eqref{eq:17} and the rounding bounds guarantee
both pre-draw tests on accurate data in the correct bin. Along the preceding argument perturbation the
largest eigenvalue is below $257\lambda$ since $\xi B^2=512\lambda$. The derivative formula above
bounds the trace error by $d\exp(257\lambda)n^{-3800}<n^{-3000}$. Thus an allowance $n^{-100}$ added to
\eqref{eq:16} on \emph{every} draw covers settlement even with rounding. At a covariance stop the
settled trace is at least
\[
 \exp(128\lambda-8\zeta)>n^{150}.
\]
At the root it is at most $d$. This proves the required covariance bound with $B=2^{12}\sqrt\lambda$.
\end{proof}

\section{Pricing and simultaneous amplification}\label{sec:6}

At each active parent use $U=G^{-1}$ and $Q$ from \eqref{eq:16}. For a matrix function $G$, $(\nabla_M
G)^*Q$ has entries $\langle\partial_{M_k}G,Q\rangle$. Define
\begin{equation*}
 \mathcal W=\mathcal L+n^{30}\mathcal E+n^{-20}\mathcal M,\quad
 c^{\rm ideal}=\frac{1}{\eta H_x}U[b_0+n^{30}b_E+n^{-20}(\nabla_M G)^*Q].
  \tag{19}\label{eq:19}
\end{equation*}
The price depends only on the settled parent. In particular the derivative of the affine mark uses the
parent matrix $Q$ held fixed. Use a recorded price $c_j$ within $n^{-3000}$ of this expression, as
justified below. Equations \eqref{eq:6}, \eqref{eq:13} and the initial trace give $\mathcal W_0\le30d$.

At a cut condition on everything through the choice of the recorded direction, including the replies of
every copy. Let $\Delta\mathcal W$ first use the affine child scalar \eqref{eq:16} plus the settlement
allowance at the new state. Equations \eqref{eq:14}--\eqref{eq:16} yield
\begin{equation*}
 \mathbb E[\Delta\mathcal W\mid\text{history through the direction}]
 \le -\kappa v_j^\top(X_*-c_j)+n^{-50},\qquad
 \kappa=\frac{\eta H_x}{B L_0}=2^{-42}H/(\lambda^2\nu).
  \tag{20}\label{eq:20}
\end{equation*}
Indeed the gradient being paired with $w/L_0$ is $b_0+n^{30}b_E+n^{-20}(\nabla_M G)^*Q-\eta Gq$. Using
the ideal direction $w=Uv_j/B$ and $q=H_xX_*$ gives the sign and coefficient in \eqref{eq:20}.
Section~\ref{sec:7} bounds the scalar and numerical errors. The affine value includes the $n^{-100}$
allowance before settlement. On a pass \S\ref{sec:5.3} shows the new trace is no greater, and on a
failed test retain the affine value. Acceptance or holding the state changes no term.

\noindent\textbf{Why amplification is valid with arbitrary ties.}\enspace Fix the incoming frame and one correct bin. Analyze its $k_{\rm rep}$ copies together. In the proof
only, freeze a copy immediately before using data from the first batch whose certified accuracy fails.
If an auxiliary measurement fails after a scalar draw, keep the unsettled affine value of that child.
All other stops also freeze. On accurate data we use the measured guards. The freeze event may be
taken to be failure of the required error bounds on the recorded fields
themselves. The continuous couplings in \S\ref{sec:7.3} only bound its
probability. Define a process for
each copy using the analytical columns \eqref{eq:9} on recorded arguments.
\begin{equation*}
 Z^{\rm pay}=\mathcal W+
 \kappa\left(\frac1\beta+\frac{\|Y_*\|_F^2}2+
            \sum_{\rm cuts} v_i^\top(X_*-c_i)\right)
 +(T-j)n^{-50},
  \tag{21}\label{eq:21}
\end{equation*}
where $j$ counts the scalar draws of this copy. At both settled and unsettled times it is at least
$\mathcal W+\kappa j/(2\beta)$ by \eqref{eq:8}. At the root it is at most $32d$ since
$\|Y_*\|_F^2/2\le40Cd/H^2$ and \eqref{eq:1} holds. No target-dependent quantity in \eqref{eq:21} is
computed.

\noindent\textbf{Order of conditioning.}\enspace Synchronize copies by iteration slots,
padding inactive copies. Let $\mathcal F_s$ contain the full joint history in slot $s$
up to, and excluding, its fresh scalar draws. Include the analytical freeze flags, determined
by the past pools and the fixed objective. Let $\mathcal G_s$ add just these draws.
Write $Z_{a,s}$ for \eqref{eq:21} just before them in copy $a$, and $\widetilde Z_{a,s}$
for its $\mathcal G_s$-measurable value just after them. The argument uses
\[
 \mathbb E\!\left[\prod_a\widetilde Z_{a,s}\mid\mathcal F_s\right]
 \le\prod_a Z_{a,s},\qquad
 0\le Z_{a,s+1}\le\widetilde Z_{a,s}\quad\text{pathwise}.
\]
The second inequality includes any measurements between the two slots. We verify these
statements in temporal order.

\begin{enumerate}
\setlength{\itemsep}{.25em}
\item \textbf{Before the private draw.}\enspace At the parent \eqref{eq:19} uses $U$ and $Q=\zeta V P_e V$ from $G,R_0$. Its recorded counterpart uses
$\widehat U,\widehat V$ there. The price is fixed before predicting. Condition now on the full joint
history through both minimizations, all replies, decisions and recorded directions in this slot. In
particular $w$ and $D_+$ are known. Keep the old value of \eqref{eq:21} until the draw. Neither $G'$
nor $V'$ occurs in the price.
\item \textbf{After the draw, before testing the child.}\enspace Each advancing copy uses its own independent private scalar. Enter its cut payment and increment $j$,
consuming one $n^{-50}$ reserve. Evaluate $\mathcal L',\mathcal E'$ at the recorded new state and use
$\mathcal M_{\rm lin}'+n^{-100}$ in $\mathcal W'$ with the old $Q$. This affine value is nonnegative
even for a child whose inverse will never be used. By \eqref{eq:20} the conditional expectation of each
updated factor in \eqref{eq:21} is at most its previous value. Given the history in step 1 the
objective is fixed, so these unsettled factors are functions of separate fresh coins. Inactive factors
are constant. The conditional expectation of their product therefore factors.
\item \textbf{After the child test.}\enspace At a measurement miss freeze analytically before using the bad data. At a lower-test failure retain the
affine value and stop. Only on an accurate pass may the trace formed with $V'=(G'+R_1)^{-1}$ replace
the affine value with its allowance, by \S\ref{sec:5.3}. Then test the covariance threshold. Such
settlements, holds, acceptances and freezes can only decrease or preserve each nonnegative factor, even
when the replies depend jointly on several copies.
\end{enumerate}

Induction over the finitely many slots bounds the terminal expected product by the product of the
initial values. The conditioning never includes the future event that all measurements are accurate.
Analytically frozen copies may continue to run in the actual joint history. For deterministic
nonanticipating reply rules a fixed objective and the finite private bit strings suffice to define the
histories. Randomized reply rules can use independent private randomness with measurable transitions,
or one may condition on a fixed realization of that randomness.

In the absence of measurement misses, an unfinished copy either stops for low curvature, stops for the
covariance threshold, or runs out of iterations. The first two have $\mathcal W>n^{28}$ by
\eqref{eq:12} or the trace bound. The last has $j\ge T-N_{\rm acc}\ge T/2$ and hence
\[
 Z^{\rm pay}\ge \frac{\kappa T}{4\beta}\ge 2^{14}D_0^2\ge 2^{14}d .
\]
Thus all copies failing with no misses has probability at most $(32/2^{14})^{16\lambda}\le n^{-100}$ by
Markov's inequality on the product. This replaces sequential repetition. For comparison, independent
randomness in the proposal batches alone would not justify multiplying the success probabilities, since
replies can depend on all the proposals.

The depth balance can also be read off before substituting constants. Acceptances cost $O(\lambda H)$
per solve. The cut cost scale is $O(d B L_0/(\eta H_x)+Cd/H^2)$ by \eqref{eq:8} and \eqref{eq:20}. The
first term is $O(d\lambda^2\nu/H)$ and the second is smaller at \eqref{eq:1}. Balancing gives
$H\asymp\sqrt{d\lambda\nu}$. Only the doubling count adds another factor of $\lambda$.

For the root and timeout inequalities explicitly, $H^2\ge D_0^2\lambda\nu$, so $\kappa T/(4\beta)\ge
2^{14}D_0^2$. Also $\kappa(1+40Cd/H^2)\le d$ since $H\le 2D_0\sqrt{\lambda\nu}$, $D_0\le 2d$ and
$C/H\le1024/\sqrt\nu$. In particular the factor penalty has the required slack.

\section{Uniform implementation and error bounds}\label{sec:7}

This section gives one deliberately loose polynomial implementation. Exact Gaussian integrals, the best
law, $q$, the true gap and all exact potentials are proof objects. All sampled results are recorded at
inverse-polynomial precision. The only quantities needed from an oracle are relative values of the
extension. At each physical entry and output check $R^\top R\succeq n^{-4}I$ and $\|x\|+\|R\|_F\le n^3$
by rational elimination and squaring nonnegative sides. The meshes used in the concentration argument
are only for analysis.

\subsection{Oracle boundary and the auxiliary batch}\label{sec:7.1}

A value batch includes $f(0)$, subtracted before rounding. For subgradients put $u=\pi p$ and query the
$m_r=n^{100000}$ interior points $t_j u$ with $t_j=(j+1/2)/m_r$, $0\le j<m_r$. Use
\[
 r_p\left(2+\frac1{m_r}\sum_j g_{t_j u}^\top u\right).
\]
All interior subgradients have norm at most one by testing small displacements in both signs. The
slopes of $f(tu)$ are monotone in $t$, between $-1$ and 1. The midpoint choice in each cell lies
between the two extreme one-sided slopes there, as does the average increment slope.

The cell oscillations sum to at most 2 by monotonicity. Thus the absolute error is at most $2r_p/m_r$
for every joint reply rule. If $u$ is approximated, use an inward rounded point and add $r_p$ times the
endpoint error by Lipschitzness. Retained scalar replies can be rounded by bisection on bounded
intervals. The baseline and all rays in a slot are simultaneous.

The following formulas first use ideal extension values. For a specified $y$ draw a smoothing
innovation $Z'$ independent of the variables determining $y$. Use the Hessian observation
\begin{equation*}
 \widehat H(y)=\frac{A}{\sigma^2}e(x+Ry+\sigma Z')\,
 R^\top(Z'Z'^\top-I)R+A\mu R^\top R+\Gamma .
  \tag{22}\label{eq:22}
\end{equation*}
Its conditional expectation is $H_f(y)$ by differentiating the physical smoothing density twice.
Importantly, this uses the independent physical noise even for a Hessian evaluated inside another
average. Conditional on $M,S$ the auxiliary batch needs these measurements.

\begin{itemize}
\setlength{\itemsep}{.25em}
\item At each $\tau_i$, draw $Y=\tau_i M+C_{\tau_i}^{1/2}Z$. Use $\widehat H(Y)$, $\widehat H(Y)Y$ and the
tensor with slices $\tau_i(C_{\tau_i}^{-1/2}Z)_k\widehat H(Y)$. Weight these by
$b_i,\gamma_i\tau_i,b_i$, respectively. Their expectations summed over nodes are $G,b_0,\nabla_M G$.
The last identity differentiates the density with respect to its mean. Storing the tensor permits
contraction with the subsequently computed $Q$.
\item Draw a shared outer $V=M+C_1^{1/2}Z$. Define $\tau_0=0$, $d_0'=1$, $d_i'=-l_i$ for $1\le i\le N$. For
each of two probes independently choose $I$ uniformly in $\{0,\ldots,N\}$ and draw fresh inner $Y'$ and
smoothing $Z'$. Form
\[
 W=(N+1)d_I'\,\widehat H(\tau_I V+\sqrt{1-\tau_I^2}\,Y').
\]
Compute the vector
\begin{equation*}
 (C_1^{-1/2}Z)\langle W_1,W_2\rangle .
  \tag{23}\label{eq:23}
\end{equation*}
Conditionally on $V$, the two ideal observations are independent with mean $R_f(V)$ for the same fixed
objective. Thus \eqref{eq:23} has expectation $b_E$ by \eqref{eq:14}. All points are chosen before
either reply. Squaring a single noisy probe adds a variance term. Independent outer draws would remove
the conditional square. Sharing the inner noises would also break the factorization.
\end{itemize}

The protection in \eqref{eq:12} uses the exact nonnegative $\mathcal E$. No sampled scalar is assumed
nonnegative. Deterministic errors from rays and rounding are bounded on the full batch below. In
particular the independence argument concerns the ideal observations and requires no independence of
the chosen subgradients.

For a concrete failure of the independent-outer variant, take the one-node illustration
$H_f(v)=1+\tfrac12\sin v$ in one dimension. This is a bounded positive Hessian. Its residual is
$R_f(v)=-\tfrac12 e^{-(1-\rho^2)/2}\sin(\rho v)$. At $M=S=0$ the square of the outer average is zero
and its mean derivative is zero. After a step with $0<w^2<1/2$, the new outer average is a nonzero
constant times $\sin(\rho wz)$ as a function of the scalar $z$. Its square has strictly positive
expectation even under the untilted scalar. Thus \eqref{eq:15} would already fail at this first step
for the square of the outer average. The conditional square avoids this extra drift.

\subsection{One ordinary pool for every local gradient}\label{sec:7.2}

At the proposal $(u_c,P_c)$ draw $W,Z'$ and get $e(x+R y+\sigma Z')$ at $y=u_c+P_cW$. For $(u,P)$ in
the local region define
\[
 V=P^{-1}(y-u),\quad
 Q_{\rm loc}=\frac{\det P_c}{\det P}\exp[(\|W\|^2-\|V\|^2)/2].
\]
Weight the extension value by $A Q_{\rm loc}$ for the value and multiply further by
\[
 \big(P^{-1}V,\ \operatorname{sym}(P^{-1}(VV^\top-I))\big)
\]
for the gradient. These are the likelihood ratio and derivatives of the candidate log density at a
fixed $y$. Add the known term $A\mu(\|x+Ru\|^2+\|RP\|_F^2)/2-\log\det P$ and its gradient. The exact
expectations give $J,\nabla J$. Use a separate pool for the current point in the same round.

For a dimension-uniform moment bound put $m=P_c^{-1}(u-u_c)$, $\Sigma=P_c^{-1}P^2P_c^{-1}$. Then
$\|m\|\le16r\sqrt\lambda$ and $\|\Sigma-I\|_F\le32r+256r^2<.032$ by expanding the two factors. In an
eigenbasis with eigenvalues $s_i$, completing each one-dimensional square gives
\[
 \log\mathbb E Q_{\rm loc}^4
 =\sum_i\left[-\frac32\log s_i-\frac12\log(4-3s_i)
                    +\frac{6m_i^2}{4-3s_i}\right].
\]
The log terms together vanish to first order at 1 and are at most $10(s_i-1)^2$ by bounding their
second derivative on this interval. Hence the sum is at most $10(.032)^2+7(16r)^2\lambda<\log n$. This
is where the extra $\sqrt\lambda$ allowed in the mean costs only a fixed polynomial in the batch.

\subsection{Explicit finite sampling budgets}\label{sec:7.3}

Use $n^{160000}$ rows per pool or node, with independent rows before deterministic oracle
perturbations. Guard $\|M\|\le n^6$ (automatic with $T<n^4$, $\|w\|\le1$ and $|z|\le2L_0$), $0\preceq
S\preceq I/2$, and the physical and box bounds. The following estimates apply even when the guess of
the optimum value is wrong, provided the proposal passes its guards.

\begin{enumerate}
\setlength{\itemsep}{.25em}
\item Every unweighted ordinary entry and every entire scalar entry of \eqref{eq:22}, its three uses above
and \eqref{eq:23} has fourth norm below $n^{200}$. For instance $\|Y\|$ and $\|V\|$ in the auxiliary
experiment are bounded by $n^6$ plus a sum of at most three Gaussian norms. The extension satisfies
$e(p)\le3(1+\|p\|)$. The score in \eqref{eq:22} costs at most $n^9(1+\|Z'\|^2)$ before the extension.
The product in \eqref{eq:23} costs two such scores, $(2N+2)^2$, a Frobenius pairing and one additional
normal factor. In the ordinary pool use $\|P^{-1}\|\le16$ and the box radii $\le n^2$. These bounds
give the stated margin, for example using $\|\|Z\|\|_{p}\le\sqrt{pd}$ for even $2\le p\le64$ from the
Gaussian moment recursion and the triangle inequality in $L^{p/2}$. By Cauchy--Schwarz a weighted
ordinary entry has second norm at most $n^{201}$.
\item Set whole summands to zero, keeping the fixed denominator, for rows outside the coordinate window
$[-n,n]$ and clip the ordinary log ratio to $[-48000\log n,48000\log n]$ before exponentiating. The
window bias is below $n^{-30000}$ by Cauchy--Schwarz and the Gaussian tail. Above the upper cutoff the
bias is at most $n^{201}(n/n^{192000})^{1/2}$ by the fourth moment and Markov. Raising the tiny ratios
to the lower cutoff costs $\le n^{200-48000}$. These bounds also cover single-point comparison pools.
\item On this window all clipped scalar entries, and their Lipschitz bounds in the local candidate and in the
sampled coordinates inside the window, are below $n^{48300}$. Indeed the normal norms are $\le n^2$,
the extension is 5-Lipschitz, and derivatives of the ordinary log ratio use $P^{-1}$ and at most
quadratic polynomials in $V$. The exponential after clipping is $n^{48000}$-Lipschitz. Use Frobenius
error $n^{-300000}$ for the ramp and for the roots and inverse roots of $C_t$ on $[1/2,1]$ by
\S\ref{sec:7.5}. Matrix and vector sums here have fewer than $n^{10}$ terms per row. The bound includes
perturbations of a relative extension value and of the known correction.
\item For a bounded variable in $[-K,K]$ the average of $m$ independent copies has deviation $t$ with
probability at most $2e^{-mt^2/(2K^2)}$. Indeed the log moment generating function of the centered
variable has second derivative equal to a tilted variance, bounded by $K^2$. Integrate twice, use
independence and optimize exponential Markov in both signs. Use $K=n^{48300}$ and $t=n^{-12000}$. For
the ordinary pool apply the bound on a theoretical mesh of spacing $n^{-80000}$ of the feasible region.
Its log size is $O(d^2\log n)$ by subdividing a containing cube into cells of diameter at most this
spacing and taking one point per occupied cell. Interpolate the clipped expectations and the sample
sums by the same Lipschitz bound. This union bound covers every adaptive local iterate. Auxiliary data
require only a union over the polynomial number of entries. No mesh is constructed.
\item For finite coins use a grid of mesh $\Delta=n^{-300000}$. On $[-n,n]$ put
masses proportional to midpoint normal densities. Round cumulative probabilities down to a
dyadic grid of step $\Delta^3$, retaining the endpoint one, and use a fixed-length uniform bit
string. Count the two continuous tails as mismatches. The law of the cells differs from that of
the continuous normal by $O(\Delta)$ in total variation, including those tails, since
the integral of the absolute density derivative is bounded. Compute each unnormalized mass as cell
width times midpoint density (up to a common normalizing constant) to absolute error $\Delta^3$ before
normalization and use nonnegative rounded masses. The $2n/\Delta$ cells incur a total
mass error $O(n\Delta^2)$ from evaluation and cumulative rounding. This one-dimensional table
is reused independently in each coordinate. No Cartesian product table is formed. Round the
cumulative probabilities of the uniform index in \eqref{eq:23} in the same way.
Couple each fresh draw to its ideal cell conditional on the preceding history, charging all
mismatches by a union bound. On matching cells, the Lipschitz estimates
give negligible error. Use inward endpoint and reply precision $n^{-300000}$ and the ray count of
\S\ref{sec:7.1}. On the window each $r_p\le n^{30}$, so even after the maximal clipped weight and the
two factors in \eqref{eq:23} the deterministic error is below $n^{-30000}$. Each ideal probe can be
perturbed with knowledge of all the other probes. The bound is pathwise.
\item The number of guesses (bins) is below $n^{541}$. Including repetitions, slots, coordinates, nodes and
all solves, there are fewer than $n^{600}$ pools and fewer than $n^{161000}$ scalar random coordinates
before ray expansion. Conditional on any past the fresh ideal pools obey the same bounds. Combining the
preceding estimates yields total failure probability below $n^{-1000}$ for the sampling tolerances.
Equivalently one can union bound first misses at guarded requests. We can use joint errors $n^{-11000}$
for $G,b_0,b_E,\nabla_M G$ and ordinary values and gradients, including summation and evaluation errors
by using guard digits. Each oracle row costs at most two extension endpoints plus any shared baseline
or the midpoint rays. Even counting \emph{all rounds together}, $n^{270000}$ bounds the number of
queries.
\end{enumerate}

All bounds are for fixed exponents. The sampling proof involves no factor of the dimension of a
polynomial space of degree $N$.

\subsection{Finite guards, prices and scalar coins}\label{sec:7.4}

At each visited state retain the symmetrized rational measurement $\widehat G$. Abort the copy if
$\|\widehat G\|_F\ge n^{100}$. On accurate data the bound follows from \eqref{eq:11} and $\|H_f\|_F\le
n^9$. Before inversion, approximate $\lambda_{\min}(\widehat G)$ to absolute error at most $1/64$ by
bisection and pass if the result is at least $1/4$. Use the other $1/64$ of the allowance for
measurement. Indeed the Rayleigh minimum changes by at most $\|\widehat G-G\|\le n^{-11000}<1/64$ on
accurate data. The total error against $\lambda_{\min}(G)$ is at most $1/32$. By \eqref{eq:12} a
failure forces $\sqrt{\mathcal E}>7/32$, while a pass gives $\lambda_{\min}(G)\ge7/32$ and
$\lambda_{\min}(\widehat G)\ge15/64$. Also check $\widehat G\succeq I/8$ exactly before use.

For bisection start from $[-n^{100},n^{100}]$ and use positive semidefiniteness after a scalar shift.
For exact PSD tests one can eliminate a positive diagonal pivot by a Schur complement, rejecting a
negative diagonal or a nonzero entry in a zero diagonal row. Check exact $S\prec I/4$ before continuing
and the proposal bounds of \S\ref{sec:5.3} before sampling. Check $\|M\|\le n^6$ at visits. It follows
already from $T<n^4$, $\|w\|\le1$ and the scalar support bound.

For $U$ and $V$ the inverse difference identity gives measurement errors below $128n^{-11000}$ at
active parents. Compute $Q$ by replacing $G$ in \eqref{eq:16} by $\widehat G$ everywhere. The exact and
recorded exponential arguments have top eigenvalue at most $128\lambda$ at active parents, bottom
eigenvalue at least $-8\zeta$. The same holds on their connecting segment. The exponential derivative
in \S\ref{sec:5.3} bounds the error amplification in Frobenius norm by $\exp(128\lambda)$. This leaves
joint error below $n^{-10000}$ in $Q$ and $\|Q\|_F<n^{470}$. A stopped large trace need never be
computed. The analytic bounds on $H_f,\psi$ and Gaussian moments give $\|b_0\|,\|b_E\|,\|\nabla_M
G\|_F\le n^{100}$.

The price \eqref{eq:19} has norm below $n^{1000}$ and can be recorded to norm error at most $n^{-3000}$
since $\eta^{-1}<n$, $H_x\ge1$. Abort on a recorded price of norm exceeding $n^{1500}$. Use the
recorded $\widehat G$ itself in the two prediction problems. There is no need for the prediction to be
continuous in the empirical price or metric. The recorded direction $w$ uses the precision of
\S\ref{sec:5.3}. Keep exact dyadic sums for $S,M$.

\noindent\textbf{Computing the small quadrature rule.}\enspace
Here $m=O(\lambda)$. There is no need to invert a moment matrix or resolve eigenvectors
numerically. The characteristic polynomials of the leading blocks of $J_m$ satisfy
$p_0=1,p_1=x,p_{j+1}=xp_j-jp_{j-1}$. Each eigenvalue is simple by the eigenvector
recursion in \S\ref{sec:5.2}. The discriminant of the monic integer polynomial $p_m$
is therefore a nonzero integer. Indeed the squared Vandermonde determinant is the determinant
of the Gram matrix of the monomials evaluated on the roots, whose entries are power sums
$\operatorname{tr}(J_m^k)$. These are integers by the closed-walk expansion, since each
edge in a closed walk on the path is traversed equally often in each direction.
All gaps are at most $4\sqrt m$, so even the crude lower bound $(4\sqrt m)^{-m^2}$
for the minimum gap suffices.

To bisect for each ordered root, the count of eigenvalues below a rational shift $x$ is the negative
index of $J_m-xI$. Congruence by $\operatorname{diag}(1,1,1/\sqrt{2!},\ldots,1/\sqrt{(m-1)!})$ makes
its entries rational. Inertia counts dimensions of maximal negative and positive subspaces by
diagonalization, so symmetric elimination preserves the count. If all available diagonals are zero but
an off-diagonal is nonzero, a sum of two coordinate vectors supplies a nonzero pivot. Zero rows can be
discarded. Bisection to any polynomial number of bits thus costs polynomial arithmetic including any
equality at a root.

The eigenvector recursion gives the mass function
$w(x)=(\sum_{j=0}^{m-1}p_j(x)^2/j!)^{-1}$ at each root. For $|x|\le3\sqrt m$ the
polynomials and their derivatives are bounded by $(10m)^{2m}$ by induction. The denominator
is at least one, so $|w'|\le2m(10m)^{4m}$. For instance, bisect to node error
\[
 \delta_z\le n^{-6000}(10m)^{-10m^2}.
\]
Use exact rational recurrence at the dyadic nodes and multiply the masses by the tilt.
The total absolute mass error is below $n^{-5500}$ by the derivative bound. All masses
remain positive. Normalize and round cumulative probabilities down on a mesh of spacing
$n^{-6000}(16m)^{-8m}$ rounded down to a power of two, retaining the endpoint
one. This costs at most $2m n^{-6000}$ more in absolute mass. Before the
cumulative rounding, the denominator bound gives each normalized mass at least
$1/(8m(10m)^{4m})$ even at the approximate nodes. Thus every atom is retained.
The node and probability errors are thus below $n^{-5000}$, the latter in total variation
on the \emph{indices}. The required precision is $O(m^2\log(2m)+10000\lambda)$ bits.
A fixed-length private bit string samples the index. The support expands by at most
$n^{-5000}$.

On its support, the weighted one-step expectations and their first derivatives in $z$ are bounded by
$n^{900}$ from the same moment and score bounds as in \S\ref{sec:5.2}. Hence discretization costs less
than $n^{-3000}$ in \eqref{eq:20}. At the parent the directional and price errors contribute less than
$n^{900-3000}$ by \eqref{eq:14}--\eqref{eq:16} and the guard bounds. Together with the quadrature error
and the $n^{-100}$ settlement allowance these fit $n^{-50}$. This is a one-step estimate on the actual
recorded history. No coupling of long trajectories through numerical branching is necessary.

\subsection{Polynomial convex minimizations}\label{sec:7.5}

For clarity we describe how to implement all solves to any of the specified inverse-polynomial
tolerances. No convergence claim relies on a small change between successive iterates.

\noindent\textbf{Base projection.}\enspace Both $\mathcal D$ and $K_0$ are products of a mean ball and a spectral interval intersected with a
Frobenius ball. Their diameters are below $n^4$, and $(0,I)$ and $\mathsf L^{-1}(0,I)$ are centers of
interior balls of radii $1/4$ and $1/(4H)$, respectively. In particular the mean radius in the
normalized box is $1280d/H$, and $C$ is greater than one by a fixed margin. Project the mean radially.
For a symmetric input $Y$ the factor projection is obtained by clipping the eigenvalues of $\alpha Y$
to the prescribed interval, with $\alpha=1$ unless the Frobenius bound is violated. In the latter case
decrease $\alpha$ to achieve equality. Indeed for a squared ball multiplier $t\ge0$ the penalized
squared distance reduces to projection of $Y/(1+t)$ on the interval. In a diagonalizing basis,
off-diagonal entries only increase the squared distance and diagonal entries must lie in the interval.
Complementary equality for the ball then proves optimality. The clipped norm is continuous and
nondecreasing in $\alpha\in[0,1]$ since the floor is positive. The matrix is $\|Y\|_F$-Lipschitz there.

Exact eigenvectors are unnecessary. On $[-K,K]$ a scalar Lipschitz function has a degree-$j$ Bernstein
approximant with uniform error $\le K\,\mathrm{Lip}/\sqrt j$. After rescaling, the polynomial at
$x\in[0,1]$ is the expectation of the function at a binomial proportion of mean $x$ and variance
$\le1/(4j)$. The spectral theorem passes the bound to operator norm, with $\sqrt d$ loss in Frobenius
norm. Evaluate the polynomial by rational arithmetic on rounded rational arguments. On $[0,1]$ the
Bernstein basis weights are nonnegative and sum to one, so rounding the scalar coefficients uniformly
costs at most their maximal error in operator norm. One may use the recursion of successive convex
interpolation on the commuting polynomials in the scaled matrix, with exact rational intermediates and
final rounding. This implements clipping and the ramp, as well as square roots and inverse roots on
intervals separated from zero.

Bisection in $\alpha$ with accurate norm tests suffices. At an ambiguous test the computed radius is
within a prescribed tolerance of the bound. If $P_1,P_2$ are exact clipped factors at ordered
parameters, their ordered nonnegative eigenvalues give $\|P_1-P_2\|_F^2\le|\|P_1\|_F^2-\|P_2\|_F^2|$.
This controls the distance even on flat intervals, including the test at $\alpha=1$. Otherwise shrink
the parameter interval using its Lipschitz bound. To ensure feasibility, if the approximate point is
within $e$ of a feasible point, mix toward the fixed interior center of inradius $s_0$ by $2e/s_0$ for
$e<s_0/4$. The mixed point has room for another $e$ of rounding by convexity. The cost is polynomial in
$1/s_0$ times $e$. This gives arbitrarily accurate feasible base projections with polynomial effort.

\noindent\textbf{Projected steps.}\enspace On a compact convex set of diameter $\le D_b$ for an objective with reported gradient norms $\le M_b$,
take $m$ projected steps of length $\alpha=D_b/(M_b\sqrt m)$ and average the pre-step points. Use upper
bounds at least one. If gradient errors are at most $e_g$, subgradient inequalities have additional
additive error $e_s$, and feasible projections are within $e_p$ of exact, the gap is at most
\[
 D_b M_b/\sqrt m+D_b e_g+e_s+(2D_b e_p+e_p^2)/(2\alpha).
\]
Indeed expand squared distance to a minimizer, use the projection inequality and add the stated
distance perturbation. Telescope and apply convexity. To achieve gap $\delta$ take the next square
$m\ge(10D_bM_b/\delta)^2$, and each remaining term $\le\delta/10$. In the ordinary optimization apply
this to the \emph{true} $J$ with the uniformly accurate field. The clipped sample estimates need not
themselves be gradients of a convex function.

\noindent\textbf{Further constraints.}\enspace Suppose convex inequalities $h_i(z)\le0$ on the base have a common point of slack $s_0>0$, which need
not be known. For $0<\delta\le1$ set $\zeta=\min(s_0/4,\delta s_0/(20D_bM_b))$ using the unpenalized
bound. Minimize on the base
\[
 F_b(z)+\frac{4(D_bM_b+1)}{\zeta}\max(0,\max_i h_i(z)+2\zeta)
\]
to gap $\delta/4$ with the enlarged subgradient bound. A comparator formed by mixing the constrained
optimum by $2\zeta/s_0$ toward the slack point incurs no penalty and increases the original objective
by $\le\delta/10$. Since the original objective range is $\le D_bM_b$, the positive tightened violation
is $\le\zeta/4$. This gives true feasibility, rounding slack and original gap below $\delta$.

Extend the negative log of a new cut below 1 by its tangent at 1. All other nonlinear terms have the
bounds of \S\ref{sec:4}. On the base every required bound is polynomial, including the coefficients of
\eqref{eq:7}. For example, $n^{100}$ bounds the unpenalized subgradient norms of the prediction
problems by \eqref{eq:9}, the cut slope bounds and $T<n^4$. The terms containing old prices are
constant in the optimization variables. A bound $n^{50}$ suffices for ordinary true gradients, the
gradients of squared distances at the projection inputs and the coefficients of the additional
constraints. For an ordinary projected step the input lies within $D_b$ of the last feasible point
because the step length times the gradient bound is $D_b/\sqrt m$.

A near-maximizing constraint gives a subgradient with additive error its deficit. For a norm within a
tiny tolerance of zero one may use zero with additive error at most that tolerance. Exact rational
branch tests suffice for the slack quadratics. Compute gradients from \eqref{eq:9} to the necessary
tolerance. After averaging, any final dyadic rounding can be preceded by a sufficiently small mix
toward the interior base center, spending less than half of the remaining additional slack and
objective allowance. One can reduce the requested gap by a factor of two first.

Use the last procedure for the prediction problems (common slack 1), and for the squared-distance
projection in \eqref{eq:7} (slack $n^{-400}/3$). Squared distance divided by two is 1-strongly convex,
so objective error $e_p^2/2$ gives distance $e_p$.

For ordinary optimization, \emph{project each step onto the base intersected with the local ball} by
using the penalty procedure only on the squared-distance objective, with the additional constraint
$\|z-y\|_{\rm loc}-r\le0$ and slack $r$ at $y$. This inner computation uses known distances. Start the
outer steps at $y$. All empirical field calls are then within the proved region. The nesting has depth
one. For example take $D_b=n^4,M_b=n^{50},m=100 n^{2508},e_p=n^{-2600}$ for the ordinary outer steps.
Then $\alpha=n^{-1300}/10$. The available $n^{-2000}$ ordinary errors suffice for gap $n^{-1200}$
because the actual diameter is $\le D_b=n^4$. Indeed the optimization term is $n^{-1200}/10$, the field
term is at most $n^{-1996}$ and the projection term at most $15n^{-1296}$. Smaller tolerances required
in the prediction problems involve only stored data, with no further oracle sampling.

\noindent\textbf{Arithmetic conventions and caps.}\enspace Rationals may be retained for predictions, constraints, prices and frame updates after the indicated
rounding. The frame products across $4\lambda$ updates have polynomial length with common dyadic
denominators. The sums defining $D,t_i$ use recorded endpoints, and the formula for each $v_i$ can be
stored with its rational input and one square root, avoiding a growing nest of radicals. Inverses of
guarded rational matrices can be computed by elimination. Determinants and minors have polynomial bit
lengths by the product expansion after clearing denominators. The interpolation coefficients can use
the factorial formula or its ratio recursion.

For exponential evaluation on arguments of magnitude $K$ use Taylor truncation with, for instance,
$\lceil100(K+\log(1/e)+1)\rceil$ terms for error $e<1$, by the factorial remainder. The same bound
holds for symmetric matrices of norm $\le K$. Compute logarithms by power-of-two scaling and the series
$2\sum_{j\ge0}t^{2j+1}/(2j+1)$ with $t=(x-1)/(x+1)$ on $1\le x\le2$. No unbounded likelihood is
exponentiated.

All the ranges and inverse error targets here are polynomial in $n$, or require only polynomially many
digits in $n$ for intermediate polynomial evaluations. For example, rational powers in one Bernstein or
Taylor evaluation have degree polynomial in $n$, and can be formed exactly on rounded rational
arguments before final rounding. Sum rounded entries using common denominators or retain guard digits
for the number of terms. Projection and optimization iterations re-round with the indicated
feasible error at each step. In particular a very small positive $r_i$ in \S\ref{sec:4.1}
poses no precision test. Compare $2r_i x_i$ with $r_i^2-t_i$ exactly, and use the slope of
the active quadratic only when needed. A rational input of polynomial bit length has a
reciprocal of polynomial bit length when nonzero. Rounded data are used at loop boundaries,
so degrees of consecutive polynomial evaluations never multiply. The grid sampling uses
fixed bit counts, including on unsuccessful runs. This bounds sequential bit work by a fixed
polynomial in $n$ apart from the stated oracle operations.

Apply the same loop limits on every branch using the a priori bounds. Reject a copy before inversion if
a required test fails, before using an out-of-range price, or on infeasible numerical outputs. Check
feasibility of recorded constraints on rational data. Correct guesses with accurate inputs satisfy the
error margins proved above. On other guesses the program need not determine whether a hidden feasible
point exists. It runs the bounded procedure, discards invalid outputs and never queries outside the
allowed domain. These checks also bound work on erroneous samples.

\section{Depth and accuracy of the Gaussian algorithm}\label{sec:8}

At the end of each solve compare \emph{all} feasible candidates by fresh ordinary value pools centered
at the candidates. This includes candidates from wrong guesses. If a correct-bin repetition has
finished and the comparisons are accurate, the selected point has gap below
$n^{-350}+2n^{-2000}<n^{-100}$ from $J_*$. Thus the entry induction continues. From \eqref{eq:21} and
the sampling bounds, a first failure across $4\lambda$ solves has probability at most $4\lambda
n^{-100}+n^{-1000}<n^{-80}$. This uses the bound conditionally at every entering frame, with no union
over hypothetical histories.

Each iteration costs at most two oracle rounds across all bins and repetitions. Allow two extra slots
for terminal settlement and comparison. The cap is
\[
 4\lambda(2T+2)=O(\sqrt d\,\lambda^{5/2}\sqrt\nu)=O(\sqrt d\,L^{11/4}J_L^{-1/4}).
\]
Section~\ref{sec:7} gives one fixed polynomial in $2d/\varepsilon$ for queries and another for work.
The $\varepsilon$ exponent is independent of all interpolation degrees and dimensions. The costs
include initialization and final selection.

On the accurate path, at $A=n$ compare the last law to the halfway interpolation between it and a point
mass at a true ball minimizer $x_*$. The new factor is $R/2$ and the mean is $(x+x_*)/2$. Convexity and
the entropy loss $d\log2$ give
\[
 \mathbb E h(x+RW)-h(x_*)\le 2(g_{\rm out}+d\log2)/n .
\]
By Jensen, the extension bound and the quadratic at $x_*$,
\[
 f(\pi x)-f_*\le[2(.08+\log2)d+5\sqrt d+1/2]/n.
\]
Use an inward rounded projection within $n^{-3}$, keeping the gap below $\varepsilon/2$. The gap is at
most 2 on every fallback or erroneous run. Thus the probability and expectation claims both hold. This proves the Gaussian bound in Theorem~\ref{thm:A}.

\section{Lower bounds by hiding entire neighborhoods}\label{sec:9}

We prove Theorem~\ref{thm:B} and the lower halves of Theorems~\ref{thm:C} and~\ref{thm:width}. The notation in this section is local. In
particular $Q$ is the width, $G$ is a gap and $D$ will denote $\log d$.

Let $K=\{x\in\mathbb R^d:\|x\|_2\le1\}$. All norms in the proof are Euclidean. A round chooses all its
centers before any reply. In the stronger radius-$r$ model, a reply is the restriction of the same
global function to the whole closed ball $B(y,r)$. The center can even lie outside $K$ for the lower
bound. Algorithms output a point in $K$. They can stop early, use advice independent of the objective,
and do unlimited local computation. We require the usual measurability of success, or of the gap for
expected error.

To see why neighborhoods pose a separate difficulty, consider a query in the span of all previously
revealed directions. A hidden linear term can have zero slope along that span and still be detected by
an arbitrarily small transverse displacement. Section~\ref{sec:9.2} lifts the support calculation by
one scalar, without increasing the dimension of a query. This gives enough room for two smoothing
operations. The finite theorem records the radius left after smoothing.

\Needspace{6\baselineskip}
\begin{theorem}[Finite neighborhood bound]\label{thm:neighborhood}
Choose integers $1\le N\le\lfloor d/2\rfloor$, $Q\ge1$. Define
\[
 U=\log(1000(Q+1)d^2),\qquad p=\sqrt{1-e^{-4U/d}},\qquad
 \frac{2p}{1+p}\le t<1,\qquad q=\frac{p+t}{2}.
\]
For any $t<C<1/t$ put
\begin{equation*}
\begin{aligned}
 b&=1-t/C, & s&=\frac{1-tC}{1+2t+tC},&
 M&=\frac{1-tC}{1+t},\\
 A&=\left(4\sum_{k=0}^{N-1}b^{2k}\right)^{-1/2},&
 a_i&=A b^{i-1},& w_i&=s^{i-1},\\
 \tau&=C a_{N+1}, & R_{\rm loc}&=(t-p)\tau/16,&
 G&=M A(bs)^{N-1}.
\end{aligned}
  \tag{B1}\label{eq:B1}
\end{equation*}
Set $\mu=\min\{R_{\rm loc},G/8\}$. Here $0<b,s,M<1$ and $A\le1/2$. Against any strategy of at most $N-1$ rounds and width $Q$, there is a
fixed, strictly convex, globally $1$-Lipschitz $C^\infty$ function $f$ with $\operatorname{Lip}(\nabla
f)\le1/\mu$ and global minimizer of norm at most $1/2$ such that
\begin{equation*}
 \Pr\{ f(X)-\min_K f\ge G/2\}\ge0.998.
  \tag{B2}\label{eq:B2}
\end{equation*}
For $0\le r\le R_{\rm loc}$ the strategy may receive the entire restriction to $B(y,r)$
and all derivatives there. The finite distribution depends only on the displayed parameters
and gives this failure probability on average against every deterministic strategy. In
\eqref{eq:B2} the displayed event is assumed measurable. With measurability only of success at
tolerance $\varepsilon<G/2$, one can instead conclude directly that some instance has success
probability at most $.002$. If $G\ge4\varepsilon$, the construction rules out both a $2/3$
success guarantee and an expected gap at most $\varepsilon$.
\end{theorem}

\subsection{Drawing directions without a measurability assumption on query maps}\label{sec:9.1}

Generate orthonormal vectors $h_1,\ldots,h_N$ one at a time. Set $P_i=I-\sum_{j<i} h_j h_j^\top$. Given
the past, draw a uniform unit vector in the range of $P_i$, then round it to a unit vector in that same
space within distance $(t-p)/2$. Use a fixed finite net in each dimension and a deterministic
orthonormal basis of the residual space, for example by projecting the standard basis and applying
ordered Gram--Schmidt, skipping zeros. The net exists by splitting a bounding cube into finitely many
cubes of diameter at most $(t-p)/2$ and picking one sphere point from each intersecting cube. Break all
ties by a fixed order. This defines a finite tree, regardless of how real draws are used to describe
the branch probabilities.

For a fixed unit vector in dimension $m$ the probability of absolute inner product greater than $p$
with a uniform direction is at most $2(1-p^2)^{(m-1)/2}$. Indeed, normalize a vector of independent
standard Gaussians, whose density is rotation invariant. Given the sum $S$ of the last $m-1$ squares,
the first absolute entry must exceed $p\sqrt{S/(1-p^2)}$. The exponential moment of a standard Gaussian
gives $\Pr(|Z|>x)\le2e^{-x^2/2}$ for $x\ge0$. Integrating this bound uses $\mathbb E e^{-a
Z^2/2}=(1+a)^{-1/2}$, by scaling the Gaussian integral.

For a probe $y$ chosen from columns through $i-1$, call the following condition regularity at $i$.
\begin{equation*}
              |h_j^\top y|\le q\|P_i y\|\quad (j\ge i).
  \tag{B3}\label{eq:B3}
\end{equation*}
To bound the failure for column $j$, condition further through $j-1$. The probe remains fixed, $\|P_j
y\|\le\|P_i y\|$, and the rounding error costs at most $(q-p)\|P_jy\|$ in inner product. If $P_j y=0$
the condition is automatic. Otherwise $m=d-j+1$ gives failure probability at most
$2(1-p^2)^{d/4}=2e^{-U}$. This conditioning does not assume Haar-distributed suffixes after rounding.

\subsection{An extra coordinate protects the older supports}\label{sec:9.2}

The danger in a maximum of affine terms is that a query far from the known span can identify several
hidden terms. A support function can dominate there. But after learning a prefix, an algorithm can move
almost exactly into that span. At zero residual, arbitrarily small perturbations can then distinguish a
hidden slab from a dropped one. We add the same positive coordinate $\tau$ to every support
calculation. Its cost is paid by the unused tail of a finite geometric sum.

For each $l\le N$ define
\begin{equation*}
\begin{aligned}
 D_l&=\{(v,z):P_l v=v,\quad \|v\|^2+z^2\le1,\quad z\ge0,\quad
             |h_j^\top v|\le t\ (j\ge l)\},\\
 W_l(y)&=\max_{(v,z)\in D_l}(v^\top y+\tau z),\\
 F_0(y)&=\max\left\{0,\ \max_{l\le N}w_l(a_l-h_l^\top y),\
                       \max_{l\le N}w_l(W_l(y)-C a_l)\right\}.
\end{aligned}
  \tag{B4}\label{eq:B4}
\end{equation*}
The coefficient of the additional coordinate is constant, so queries still have dimension $d$. All
these maxima are convex and $1$-Lipschitz, by their affine representations and the slope bound. At
$u=\sum_{j\le N}a_j h_j$ one has $\|u\|=1/2$ and
\[
 W_l(u)\le t\sum_{j=l}^N a_j+\tau=C(a_l-a_{N+1})+\tau=C a_l .
\]
Thus $F_0(u)=0$.

The simulator does not simply truncate the outer maximum. At layer $i$ retain terms through
$i$ only and drop every constraint indexed by $j\ge i$ in \emph{each} retained support.
Write $F_{0,i}$ for this global function. Its only use of $h_i$ is in the affine term.
The proof has two parts. First we may relax the retained supports without increasing them.
Then we may delete the remaining scores without decreasing the maximum.
Neither operation requires the simulator to test \eqref{eq:B3}.

Fix a regular center $y$. For every $x$ with $\|x-y\|\le4R_{\rm loc}$ put $D=\sqrt{\|P_i
x\|^2+\tau^2}$. Then
\begin{equation*}
 |h_j^\top x|\le q\|P_i x\|+(1+q)4R_{\rm loc}
 \le qD+(t-q)\tau\le tD \qquad(j\ge i).
  \tag{B5}\label{eq:B5}
\end{equation*}
For an older support $l\le i$ fix any feasible component $v_0$ along $h_l,\ldots,h_{i-1}$. The relaxed
optimal remaining vector and extra coordinate are
\[
                \sqrt{1-\|v_0\|^2}\,(P_i x,\tau)/D .
\]
This follows by Cauchy--Schwarz and $D\ge\tau>0$. The dropped coordinates have absolute
value at most $\sqrt{1-\|v_0\|^2}\,t\le t$ by \eqref{eq:B5}. The calculation includes both
$P_i x=0$, when the unused norm goes into $z$, and $\|v_0\|=1$, when no norm is left.
Maximizing over the same feasible $v_0$ proves equality even for simultaneous ties among old
slabs. For $l=i$ the value is $D$.

\subsection{Future scores cannot win anywhere in the neighborhood}\label{sec:9.3}

Divide by $w_i a_i$ and write $R=D/a_i$. The visible maximum is at least $V(R)=\max(1-tR,R-C)$. Its two
lines meet at
\[
 R_*=(1+C)/(1+t)>1,\qquad V(R_*)=M,\qquad s(1+tR_*)=M.
\]
For $j=i+k$, $k\ge1$, \eqref{eq:B5} and $\|P_jx\|\le\|P_ix\|$ bound the two scores by
\[
                     s^k(b^k+tR),\qquad s^k(R-Cb^k).
\]
Both lines have slopes between $-t$ and $1$. Their deficits from $V$ are nonincreasing to the left of
$R_*$ and nondecreasing to its right. At the crossing the first future score is at most $s(1+tR_*)=M$.
For the second,
\[
 (s^{-k}-1)M\ge k(s^{-1}-1)M=2ktR_*
             \ge kt\ge C(1-b^k).
\]
Rearranging gives $s^k(R_*-Cb^k)\le M$. It follows that on the \emph{entire closed ball} $B(y,4R_{\rm
loc})$,
\begin{equation*}
                   F_0(x)=F_{0,i}(x)\ge M w_i a_i\ge G.
  \tag{B6}\label{eq:B6}
\end{equation*}
A claim about the winning index at the center alone would not imply \eqref{eq:B6}.

\subsection{Smoothness with exact local agreement}\label{sec:9.4}

Apply the following deterministic operations both to $F_0$ and to each $F_{0,i}$. First form
$F=(F_0-G/4)_+$ and
\[
       H(x)=\min_z\{F(z)+\|x-z\|^2/(2\mu)\}.
\]
The minimum exists by growth of the quadratic and is unique by strict convexity. Write $z_x$ for its
minimizer. Testing segments from $z_x$ towards any $w$ and using convexity of $F$, then dividing by the
segment fraction and sending it to zero, gives
\[
          F(w)\ge F(z_x)+g_x^\top(w-z_x),\qquad g_x=(x-z_x)/\mu.
\]
Lipschitzness implies $\|g_x\|\le1$, so $\|x-z_x\|\le\mu$. Adding the support inequalities at two
points yields $\langle g_x-g_y,z_x-z_y\rangle\ge0$, hence $\mu\|g_x-g_y\|^2\le\langle
g_x-g_y,x-y\rangle$. Testing the same minimizer at a displaced point gives an upper tangent error
$\|x-y\|^2/(2\mu)$, and minimizing the affine support plus the quadratic gives the lower tangent. Thus
$H$ is convex with gradient $g_x$ of Lipschitz constant at most $1/\mu$. Also $0\le H\le F$ and $H\ge
F-\mu/2$, the latter by minimizing $-a+a^2/(2\mu)$ for $a\ge0$.

Let $V$ have the normalized, centrally symmetric density proportional to $\exp(-1/(1-\|v\|^2/\mu^2))$
on $\|v\|<\mu$, zero elsewhere. Its derivatives of every order extend by zero, since any fixed power of
the reciprocal boundary distance is dominated by the exponential. Define
\begin{equation*}
 \bar H(x)=\mathbb E H(x+V),\qquad
 f(x)=\frac{\bar H(x)+(G/4)(\sqrt{1+\|x\|^2}-1)}{1+G/4}.
  \tag{B7}\label{eq:B7}
\end{equation*}
Derivatives of every order may be moved onto the translated compactly supported kernel.
For the first derivative we can also average $\nabla H$ directly. Thus $\bar H$ is convex
and $C^\infty$. At \emph{every} $x\in\mathbb R^d$,
\[
 \|\nabla f(x)\|\le
 \frac{\mathbb E\|g_{x+V}\|+(G/4)\|x\|/\sqrt{1+\|x\|^2}}{1+G/4}\le1,\qquad
 \operatorname{Lip}(\nabla f)\le\frac{1/\mu+G/4}{1+G/4}\le1/\mu.
\]
Indeed $\mu<1$ and the radial function has Hessian eigenvalues $(1+\|x\|^2)^{-1/2}$
tangentially and $(1+\|x\|^2)^{-3/2}$ radially. Both are positive, giving strict convexity.

We have $\bar H(u)=0$ because $F$ vanishes on $B(u,G/4)$. The nonnegative first term and strictly
increasing, unbounded radial term force the unique global minimizer into $B(0,1/2)$. At a regular
center $\bar H(y)\ge H(y)\ge3G/4-\mu/2\ge11G/16$ by symmetry and convexity, averaging the values at
opposite displacements. The radial contribution to the numerator at $u$ is at most $G/32$. Since
$1+G/4\le9/8$, the gap from $f(u)$ is at least $7G/12>G/2$.

To track locality, write $R=R_{\rm loc}$. The full and simulated inputs to the proximal
minimization agree on $B(y,4R)$ by \eqref{eq:B6}. For any $x\in B(y,3R)$, both proximal
minimizers belong to $B(x,\mu)\subseteq B(y,4R)$, so their minimum values agree.
Convolution then preserves equality on $B(y,2R)$. The same radial term and normalization
are used on both sides. This proves identity on an open neighborhood of $B(y,R)$, including
the boundary of that ball, and hence equality of all derivatives there.

\subsection{Coupling all the replies to one fixed objective}\label{sec:9.5}

Fix the strategy's seed. Define the simulated run on \emph{every} branch of the finite tree.
At layer $i$ form all centers using earlier simulated replies, then supply the restrictions
of \eqref{eq:B7} built from $F_{0,i}$. Pad short runs, retaining the first output, and
treat the final output as a single probe at stage $N$. Extend the strategy arbitrarily
on illegal histories with the same caps. The centers at stage $i$ are functions only of
the first $i-1$ columns, including on branches where an earlier test in the analysis failed.
Consequently \eqref{eq:B3} can be applied unconditionally to each simulated probe. The
number of probe--column pairs is at most $Q\sum_{i<N}(N-i+1)+1\le (Q+1)d^2$.
Their total failure probability is at most $2(Q+1)d^2e^{-U}=.002$.

On simultaneous regularity, induction identifies every simulated reply with the restriction
of the one full function, and the output has the gap just proved. This holds for each seed.
If $\pi_h$ is the probability of a leaf and $I_h$ the actual failure indicator on its fixed
objective, we have $\sum_h\pi_h I_h\ge .998$ pointwise in the seed.
Integrating this finite sum gives \eqref{eq:B2}. For success-event measurability alone,
use failure at the desired tolerance in this argument. There is no need to integrate a
simulated transcript over seeds or to assert a uniform posterior after a real reply.

The hard function is differentiable on all of $\mathbb R^d$. On the interior of $K$ any supporting
subgradient agrees with the gradient by testing both signs of small directional increments. Hence
arbitrary batch-dependent choices of subgradients cannot evade this lower bound. The exact-value
oracle, even at boundary points, is also covered.

\subsection{Converting the finite theorem to dimension and accuracy bounds}\label{sec:9.6}

For $d\ge2$ put $D=\log d$, so $D\le D_d=D+\log 2\le2D$. All logarithmic comparisons with
Theorem~\ref{thm:B} use this equivalence. At $d=1$ the range $d^{-b}\le\varepsilon<1$ is empty.
The high-accuracy hypothesis $\ell\ge(1/4+c)\log d$ then holds for every $0<\varepsilon<1$, and
$\min\{\sqrt{d\ell},d\}\le1$. One round is necessary by the two opposite objectives in \S\ref{sec:9.8},
including their strictly convex perturbations. At $\varepsilon=1$ the zero-round convention applies.

Henceforth take $d\ge2$, $C=1$, $t=2p/(1+p)$ and $\ell=\log(1/\varepsilon)$. For
$Q\le(2d/\varepsilon)^a$ with fixed $a\ge1$, $U=O_a(D+\ell)$. The following inequalities keep the
dependence on the actual width visible.
\[
 A\ge\tfrac12\max\{N^{-1/2},\sqrt{1-b^2}\}\ge\tfrac12\max\{N^{-1/2},\sqrt t\},\quad
 1-t=\frac{e^{-4U/d}}{(1+p)^2},\quad t\le4\sqrt{U/d}.
\]
The first inequality bounds the finite series both by its number of terms and by the infinite series.
The last uses $1-e^{-x}\le x$. Also $t\ge\sqrt{D/d}$ for large $d$, since $U\ge2D$, $t\ge p$, and
$1-e^{-x}\ge x/2$ for $0\le x\le1$. Here and below the statement for larger $x$ follows by
monotonicity. In this specialization
\[
 b=1-t,\qquad s=\frac{1-t}{1+3t},\qquad M=\frac{1-t}{1+t},\qquad
 B=\log(1/(bs))\le8U/d+20\sqrt{U/d}.
\]
Indeed $-\log(1-t)\le4U/d+4\sqrt{U/d}$ and $\log(1+3t)\le3t$.

\subsection{High accuracy, including very wide batches}\label{sec:9.7}

For $\ell\ge(1/4+c)D$ with any fixed $c>0$ choose
\begin{equation*}
 T=\left\lfloor\min\left\{\lfloor d/2\rfloor-1,\,
                \frac{\log(M\sqrt t/(8\varepsilon))}{B}\right\}\right\rfloor,
 \qquad N=T+1 .
  \tag{B8}\label{eq:B8}
\end{equation*}
For sufficiently large $d$ the numerator is positive. More explicitly it is at least
$\ell-D/4-4U/d-\log64$, using $t\ge d^{-1/2}$ and $\log(1+p),\log(1+t)\le\log2$. This is $\Omega_{a,c}(\ell)$ uniformly
because $\ell-D/4\ge[4c/(1+4c)]\ell$ and $U=O_{a,c}(\ell)$. The upper bound on $B$ then gives
$T=\Omega_{a,c}(\min\{\sqrt{d\ell},d\})$, splitting at $\ell=d$. The floor ensures $G\ge4\varepsilon$.
This proves the advertised lower bound for all such widths and accuracies, including the regime
$\ell\gg d$ where replacing $t$ by a small-angle asymptotic would be invalid.

At $\varepsilon=1/d$ this is $\Omega_a(\sqrt{d\log d})$. 

\subsection{Coarser accuracies and the transition}\label{sec:9.8}

Suppose $1/\varepsilon\le d^{b_0}$ for a fixed $b_0>0$. Then $t=\Theta(\sqrt{D/d})$. Write
$z=\log_+(\sqrt t/\varepsilon)$ with $\log_+ x=\max(0,\log x)$. The necessary depth is at least a
constant times
\begin{equation*}
       \min\{\varepsilon^{-2},(1+z)/t\}.
  \tag{B9}\label{eq:B9}
\end{equation*}
For a direct check take $k=1/4096$ and $T$ the floor of $k$ times \eqref{eq:B9}, with $N=T+1$. The cap
$N\le d/2$ holds eventually since $z=O(D)$. For $t\le1/3$, $M\ge1/2$ and $B\le7t$ by $-\log(1-t)\le2t$. If $T\ge1$ then $N\le2T$. For $z=0$, $\varepsilon\sqrt N\le\sqrt{2k}$, and for $z>0$,
$\varepsilon\sqrt N\le\sqrt{2k(1+z)}e^{-z}$. In both cases
\[
 \frac{G}{\varepsilon}\ge
 \frac{e^{z-7k(1+z)}}{4\sqrt{2k(1+z)}}>4,
\]
since the logarithmic derivative in $z$ is $1-7k-1/(2+2z)>0$ and the value at zero exceeds $4$. If
$T=0$, even one round is necessary by the opposite linear objectives $\pm x_1$ with disjoint success
sets and average gap one for any fixed output.

In particular the classical $\varepsilon^{-2}$ depth remains necessary down to accuracies comparable to
$(\log d/d)^{1/4}$. At $\varepsilon=d^{-1/4}$, \eqref{eq:B9} already gives $\Omega(\sqrt{d/\log
d}\,\log\log d)$. For fixed $\varepsilon=d^{-p_0}$, $p_0>1/4$, \S\ref{sec:9.7} gives the extra
logarithmic growth to $\Omega(\sqrt{d\log d})$. These are lower estimates. No optimality of the logs
for point queries is asserted.

To recover exactly the form of Theorem~\ref{thm:B}, $t\asymp_{a,b}1/b_d$. Multiplying the argument of
$1+\log_+$ by a fixed positive constant changes it by at most a fixed additive constant and hence at
most a constant factor in either direction. For $\varepsilon=d^{-1/4}$ the logarithm is $\tfrac14\log
D+O(1)$, whereas for fixed $\alpha<1/4$ it vanishes eventually. If a strictly convex witness is desired
in the zero-round case, replace the two linear functions by $(\pm
x_1+\delta(\sqrt{1+\|x\|^2}-1))/(1+\delta)$ with sufficiently small $\delta>0$. The mean gap at every
output is at least $(1-\delta(\sqrt2-1))/(1+\delta)>\varepsilon$ by testing the two opposite unit
vectors. Hence their success sets are disjoint as well.

\subsection{A lower bound with quadratic loss in the angle}\label{sec:9.9}

The construction of Theorem~\ref{thm:neighborhood} works for long runs. For short runs its
geometric decay loses order $Nt$ in the leading constant. To distinguish nearby
integer depths we need a more accurate estimate. The key is to \emph{add} a small
multiple of the shielding support to each linear score. The support slopes have
small components in the hidden directions. Consequently a perturbation large
enough to hide the next score costs only second order in the Lipschitz bound.

\begin{lemma}[Short runs]\label{lem:short}
Let $1\le N\le d/2$, $Q\ge1$ and $0<\xi\le .002$. In this lemma use
\[
 U=\log(2(Q+1)N^2/\xi),\quad p=\sqrt{1-e^{-4U/d}},\quad
 t=2p/(1+p),\quad \tau=t/\sqrt N,\quad R=(t-p)\tau/16 .
\]
If $N^2t^2\le1/16$, then against every strategy of width $Q$ and at most
$N-1$ rounds, a fixed globally $1$-Lipschitz, strictly convex $C^\infty$ objective
with a global minimizer in the open ball satisfies
\begin{equation*}
 \Pr\left\{f(X)-f_*\ge\frac{1-10N^2t^2}{\sqrt N}\right\}\ge1-\xi .
 \tag{B10}\label{eq:B10}
\end{equation*}
This holds for the radius-$R$ oracle of Theorem~\ref{thm:neighborhood}, with the same
measurability conventions.
\end{lemma}

\begin{proof}
Use $q=(p+t)/2$ in the finite tree of \S\ref{sec:9.1} and take $D_i,W_i$
in \eqref{eq:B4} with the new $\tau$. Put
\[
 c_i=(2(N-i)+1)t,\qquad
 F_i(x)=-h_i^\top x+c_iW_i(x),\qquad F(x)=\max_{1\le i\le N}F_i(x).
\]
The constraint on $h_i$ in its \emph{own} support is important. Every affine
slope in $F_i$ satisfies
\[
 \|-h_i+c_i v\|^2\le 1+2c_i t+c_i^2\le1+4N^2t^2 .
\]
Thus $F$ is convex and has Lipschitz constant at most $L_s=1+2N^2t^2$.

At a regular center in layer $i$ take any $x$ in its closed $4R$-ball and
write $D=\sqrt{\|P_i x\|^2+\tau^2}$. The proof of \eqref{eq:B5} applies
verbatim. All retained supports are unchanged on dropping constraints $j\ge i$,
and $W_i(x)=D$. For $j>i$, $W_j(x)\le D$ by inclusion of the residual spaces.
Hence
\[
 F_i(x)\ge(c_i-t)D\ge(c_j+t)D\ge F_j(x),\qquad
 F_i(x)\ge0.
\]
The middle inequality is tight for adjacent coefficients. At $i=N$ the
nonnegativity still holds. Ties therefore cause no problem for the simulated
maximum, which keeps the scores through $i$ and relaxes all their supports.

Take $u=(1-t^2)\sum_{j=1}^N h_j/\sqrt N$. Its norm is $1-t^2$.
The slabs and the lift give $W_i(u)\le (N+1)t/\sqrt N$, so
\[
 F(u)\le\frac{-1+t^2+(2N-1)(N+1)t^2}{\sqrt N}
 \le -A_s,\qquad A_s=\frac{1-4N^2t^2}{\sqrt N}.
\]
Set $H=(F+A_s)_+/L_s$ and $\omega=t^2/\sqrt N$. Convolve $(H-\omega)_+$
with the bump in \S\ref{sec:9.4} of radius $\min(R,\omega)$, add
$\omega(\sqrt{1+\|x\|^2}-1)$ and divide by $1+\omega$. The convolution
vanishes at $u$ since $H$ is $1$-Lipschitz and $H(u)=0$. Thus the strictly
convex objective has a global minimizer of norm at most $\|u\|$, and its
Lipschitz constant is at most one. At a regular output Jensen's inequality
bounds its gap from below by
\[
 \frac{A_s/L_s-2\omega}{1+\omega}\ge\frac{1-10N^2t^2}{\sqrt N}.
\]
Indeed $(1-4x)/(1+2x)\ge1-6x$ for $x\ge0$. As in \S\ref{sec:9.4}, the
simulator uses the same constants and kernel, leaving equality on an open
neighborhood of the requested ball. There are at most $(Q+1)N^2$ probe--column
pairs including the output. Their total failure probability is at most
$2(Q+1)N^2e^{-U}=\xi$. The finite averaging argument of \S\ref{sec:9.5}
completes the proof.
\end{proof}

\noindent\textbf{The integer test.}\enspace
Take $\xi=.002/d$ in Lemma~\ref{lem:short}. Here $t^2\ge1/d$ for $d\ge2$,
by $1-e^{-x}\ge x/2$ for $0\le x\le1$ and monotonicity thereafter.
The probability times the gap threshold is therefore at least
$(1-11N^2t^2)/\sqrt N$. Put $A_0=\varepsilon^{-2}$ and
$m=\lceil A_0\rceil-1$. A sufficient condition for the necessity of $m$
rounds, with $t$ evaluated at $N=m$, is
\begin{equation*}
          2m\le d,\qquad A_0-m>22 A_0^3 t^2 .
          \tag{B11}\label{eq:B11}
\end{equation*}
Indeed $A_0-m\le1$ implies $m^2t^2<1/22$, and
$1-\varepsilon\sqrt m\ge(A_0-m)/(2A_0)>11m^2t^2$. Thus $m-1$ rounds
fail for either guarantee. The left side of the strict test is one at
reciprocal square roots.

For fixed $\varepsilon$ the difference $A_0-m$ is positive and
$t^2\le16U/d=O(D_d/d)$ at polynomial width. The same estimate gives the
integer lower bound at $A_0=k=o(b_d^{2/3})$ integral. More generally, if
$A_0\to\infty$ and $A_0=o(b_d)$, try $\lfloor(1-\gamma)A_0\rfloor$ rounds
for each fixed $0<\gamma<1$, with $N$ one larger. Then $N^2t^2=o(1)$
and the ratio of the lower estimate to $\varepsilon$ tends to
$1/\sqrt{1-\gamma}>1$. Letting $\gamma$ decrease to zero gives the
leading constant in Theorem~\ref{thm:C}. All these uses have polynomial
width in $d$ since $1/\varepsilon$ is at most polynomial in $d$.

\section{Using one batch throughout a ball}\label{sec:0}

Put $r_y=\max(1,\|y\|)$, $\pi y=y/r_y$ and $e(y)=r_y(2+f(\pi y)-f(0))$. Section~\ref{sec:2.1} proves
that $e$ is convex and $5$-Lipschitz. Write $e_*=\min e$. Fix a minimizer $x_*\in K$ of $f$, also a
minimizer of $e$. As in \S\S\ref{sec:1}--\ref{sec:8}, the symbol $\varepsilon$ denotes the
supplied dyadic lower approximation when one is used. We use $n=2^\lambda$ as defined in \S\ref{sec:1},
so $n\ge 2^{65536}(2d/\varepsilon)$ and $\lambda=\Theta(L)$. The following sampling fact uses the
oracle conversion and bounded-mean estimate proved in \S\ref{sec:7}.

\subsection{One batch for a neighborhood}\label{sec:0.1}

Let $Z$ be standard Gaussian in $\mathbb R^d$, $j_d=1+\lfloor\log_2(2d)\rfloor$ and $s_d=\lfloor\sqrt{j_d}\rfloor$. For $\varepsilon/8\le\delta\le1$ use
\[
 \sigma_\delta=\frac{\delta}{256\lceil\sqrt d\rceil},\qquad
 F_\delta(x)=\mathbb E e(x+\sigma_\delta Z).
\]
Then $e\le F_\delta\le e+\delta/32$ by Jensen and Cauchy--Schwarz, $\|\nabla F_\delta\|\le5$, and
$\|\nabla^2 F_\delta\|\le 5/\sigma_\delta$ by moving one derivative onto the normal density. At a
center $y$ with $\|y\|\le16$, one batch estimates both value and gradient uniformly for
$\|x-y\|\le\sigma_\delta s_d$ to error $n^{-2000}$. An extra point can use a separate pool in that batch.

Indeed, sample $Y=y+\sigma_\delta Z$. Put $h=(x-y)/\sigma_\delta$, $R=\exp(h^\top Z-\|h\|^2/2)$. The
observations are $R e(Y)$ and $R e(Y)(Z-h)/\sigma_\delta$. Changing density and differentiating prove
unbiasedness. Here $\mathbb E R^4=e^{6\|h\|^2}\le e^{6j_d}\le n^{20}$. On the window $\|Z\|_\infty\le n$
the unweighted factors and their Lipschitz constants in $x,Z$ are below $n^{30}$ since
$1/\sigma_\delta\le n^2$. Their Gaussian $L^4$ norms are also below $n^{30}$. Consequently the weighted
$L^2$ norms are below $n^{40}$. With the log ratio clipped at $\pm48000\log n$, the upper-tail bias is
at most $n^{40}(n^{20-192000})^{1/2}$ and the lower-tail bias is at most $n^{30-48000}$. Zeroing
outside the window costs less than $n^{-30000}$ by the Gaussian tail. The clipped bounds and Lipschitz
constants are below $n^{48300}$. Thus the grid, union bound, sampling, rounding and ray estimates in
\S\S\ref{sec:7.1} and~\ref{sec:7.3} apply with the same budgets. There are fewer than $n^{10}$ pools in these
algorithms, so the chance of any miss is below $n^{-1000}$. This uniformity permits a sequence of local
operations on the same pool.

\subsection{The elementary upper bound}\label{sec:0.2}

For either interface use the algorithm of \S\ref{sec:0.4} at the supplied dyadic
tolerance $2^{-j}$. Its horizon is the exact integer $4^j$, so the depth is
$4^j-1=O(\varepsilon^{-2})$. In particular this use of the integer algorithm
requires no comparison involving the original real tolerance.

Recall the projection inequality. For $p=\operatorname{proj}_K y$
and $q\in K$, differentiation toward $q$ gives $(y-p)^\top(q-p)\le0$. Thus
$\|p-q\|^2\le\|y-q\|^2-\|y-p\|^2$, also for any other closed convex feasible set.
We will use a second elementary observation repeatedly. With gap at most
$\varepsilon/2$ except on an event of probability $\le n^{-1000}$ and feasible output
on every execution, the expected gap is at most $\varepsilon/2+2n^{-1000}<\varepsilon$.

\subsection{A local rejection costs squared distance}\label{sec:0.3}

Start at zero with true gap at most one. Use phases $\delta=1/2,1/4,\ldots$ ending at the first
$\delta\le\varepsilon/4$. A phase starts with $x\in K$ of true gap $\le 2\delta$, so $F=F_\delta$ has
$F(x)-e_*<3\delta$. Set $v=0$. Take the largest $s=2^{-j}$, $j\ge0$, with $r=s^3\le\sigma_\delta s_d$
and set $\theta=s^2$. Each iteration forms
\[
 y=(1-\theta)x+\theta v.
\]
Use \S\ref{sec:0.1} at $y$ and $x$. Minimize $F$ over the entire closed ball $B(y,r)$ in $\mathbb R^d$,
allowing points outside $K$, to additive $n^{-1200}$ using projected gradient steps on the pool as in
\S\ref{sec:7.5}. Use $D_b=2$, $M_b=6$, $m=(120n^{1200})^2$ and feasible projection error $n^{-2600}$.
Start at $y$. Abort with zero if the norm of any reported gradient exceeds 6, including the gradient at
the returned point. Keep this fixed iteration cap on inaccurate pools too. The guard cannot fire on
accurate data because the true norm is at most 5. The step length is $1/(360n^{1200})$, so the three
nonzero terms in the projected-step estimate of \S\ref{sec:7.5} are at most $n^{-1200}/10$,
$2n^{-2000}$ and $900n^{-1400}$, respectively. The average is feasible and can be kept rational.

Let $z$ be this answer and $g$ its estimated gradient. The computation uses only interior or feasible
point calls to $f$ through the extension. For every $w$ in the local ball the segment test at fraction
$n^{-600}$ gives
\[
 g^\top(w-z)\ge -n^{-500}.
\]
In fact Taylor's error after division is at most $10n^{-600}r^2/\sigma_\delta$, the minimum error
contributes $n^{-600}$, and gradient error costs at most $2rn^{-2000}$. Minimizing the linear form on
the ball yields $g^\top(y-z)\ge r\|g\|-n^{-500}$.

If the estimated drop $\widehat F(x)-\widehat F(z)$ is at least $\theta\delta/8$, replace $x$ by $z$
and keep $v$. This decreases $F$ by at least $\theta\delta/10$. Otherwise keep $x$, and for $g\ne0$
update $v$ to the projection of $v-sg/\|g\|$ on $K$. For $g=0$ simply keep $v$.

To verify the rejection, suppose $F(x)-e_*>\delta/2$. Write $\Delta=F(x)-F(z)$ and
$w_*=(1-\theta)x+\theta x_*$. The supporting inequality at $z$ evaluated at $w_*$ and convexity on
$[x,x_*]$ give
\[
 \Delta\ge\theta(F(x)-F(x_*))+r\|g\|+\theta g^\top(x_*-v)-2n^{-500}.
\]
Here $\|w_*-z\|\le r+2\theta$. Since $F(x_*)\le e_*+\delta/32$ and $\Delta<\theta\delta/8+2n^{-2000}$,
a rejection forces $g\ne0$ and
\[
 \langle -g/\|g\|,x_*-v\rangle\ge r/\theta=s.
\]
Hence squared distance to $x_*$ drops by at least $s^2=\theta$ before rounding. Use the recorded
rational gradient, testing zero exactly, and compute the normalized step and inward projection to total
error $n^{-100}$. This is possible by scalar bisection and scaling a nonzero vector by its largest
absolute coordinate before normalization. The drop is at least $\theta/2$ after rounding. The
inequalities use $\theta,\delta>n^{-4}$.

As long as the gap stays above $\delta/2$, there are at most $30/\theta$ acceptances and $2/\theta$
rejections. Run $\lceil40/\theta\rceil$ iterations. Once below the threshold, monotonicity preserves
it. All accurate iterates satisfy $\|x\|\le e(x)\le e_*+3\delta\le5$ and the centers are guarded by 16.
A guard violation aborts with zero. Project $x$ into $K$ by $\pi$ from \S\ref{sec:2.1}, rounding inward
to $n^{-100}$. Its true gap is below $\delta$ by the extension inequality. Thus the phase invariant
holds, and the same error-probability accounting as in \S\ref{sec:0.2} applies. Finally
$r>\sigma_\delta s_d/8$ and $1/\theta=r^{-2/3}$. Summing the geometric series over phases costs
$O((b_d/\varepsilon)^{2/3})$ rounds. This gives the remaining bounds in Theorem~\ref{thm:A}, using one batch per iteration.

\section{How much is the last batch worth?}\label{sec:0.4}

We now prove the upper bound in Theorem~\ref{thm:C} and the matching
finite-dimensional improvement in Theorem~\ref{thm:width}. At tolerance $1/2$,
for example, three rounds attain the ideal bound. To see why finite information
is enough even at equality, we keep track of what a nearly worst-case path
would have to look like.

\subsection{Supports and a path inequality}\label{sec:path}

The integer algorithm takes $N=\lceil\varepsilon^{-2}\rceil\ge2$.
Equivalently, use doubling and binary search for the first integer $j$ with
$j\varepsilon^2\ge1$, including equality. The comparison concerns the
tolerance itself and cannot be inferred from the oracle replies.
For the fixed-round result we can prescribe any $N\ge2$ directly.

Put $P=4096dN$, $a=N^{-1/2}$ and $e_0=P^{-24}$. Throughout this section
$P$ is a scalar. Starting at $v_1=0$, let
\[
 x_i=\frac1i\sum_{j=1}^i v_j,\qquad
 v_{i+1}\simeq\operatorname{proj}_K(v_i-a g_i).
\]
Here $\simeq$ denotes a point in $K$ within $e_0$ of the projection. We choose
$g_i$ from one batch near $x_i$ for $i<N$, then return $x_N$. A final support
and projected step at $x_N$ are used only in the proof. All $x_i$ have norm
at most $1-1/i$ since $v_1=0$. A probe $y$ supplies a vector $b$ satisfying
\[
 \|b\|\le1,\qquad f(w)\ge f(y)+b^\top(w-y)-e_0\quad(w\in K).
\]
Use at most $2d+1$ probes per step, with $\|y-x_i\|\le1/(4N)$.
For subgradients, round inward within $e_0/4$. This costs at most $e_0/2$
in the support inequality by the diameter of $K$.

For values we give a finite-grid version of randomized differencing
\cite[\S3.1]{LSV}. Let $B$ be the least power of two at least $P^{80}$ and put
$\Delta=P^{-40}/B$. For a probe $y$, sample $k$ uniformly in $\{0,\ldots,B-1\}^d$.
At $p=y+\Delta k$ and at $p+\Delta e_j$ for all $j$, query values simultaneously.
All these points and $p-\Delta e_j$ are interior since $1/(4N)+2\sqrt d\,P^{-40}<1/N$.

For the analysis write $D_j^+,D_j^-$ for the forward and backward differences at $p$,
divided by $\Delta$. Any support $g$ at $p$ satisfies $D_j^-\le g_j\le D_j^+$ and
$\|g\|\le1$. Such a support exists at every interior point by separation of the epigraph.
Conditional on all other grid coordinates, the sum of $D_j^+-D_j^-$ over $k_j$ telescopes
to the difference of two slopes in $[-1,1]$. Thus
\[
 \Pr\{\textstyle\sum_j(D_j^+-D_j^-)>P^{-30}\}\le 2d P^{30}/B.
\]
Only forward differences are computed. Subtract the common baseline and round each value within
$P^{-160}$. The error in their vector is at most $2\sqrt d\,P^{-160}/\Delta<P^{-30}$.
On the good event, projection onto the unit ball and inward rounding within $P^{-30}$
give a vector within $3P^{-30}$ of $g$. Its support error at $y$ is at most
$2\|p-y\|+6P^{-30}<e_0$. This argument holds conditionally at every requested probe.
Over $(N-1)(2d+1)$ probes the failure probability is below $P^{-40}/2$ by a union bound.

All step lengths and projections
can be approximated by scalar bisection with inward rounding, using fixed dyadic denominators
for the recorded points. Averages of those points use just the additional divisor $i$.
The support tests compare squared rational norms and use polynomial work in $d,N$.
In particular, all probes at a given step, all their differences and the
common baseline $f(0)$ fit in one batch.

\noindent\textbf{The unused terms in the last-iterate bound.}\enspace
Let $q$ minimize $f$ on $K$, write $f_i=f(x_i)$ and suppose $\|g_i\|\le1$
with supporting error $E_i\ge0$ at $x_i$. At $i=N$ take an exact supporting
vector and $E_N=0$. Define
\[
 r_i=v_i-a g_i-\operatorname{proj}_K(v_i-a g_i),\qquad
 s_i=f_{i-1}-f_i-g_i^\top(x_{i-1}-x_i)\quad(i\ge2),
\]
where $r_1$ uses the same formula and $s_1=0$. Then
\begin{equation*}
 \begin{split}
 \sum_{i=1}^N\left(\frac{1-\|g_i\|^2}{2\sqrt N}
 +\frac{\sqrt N}{2}\|r_i\|^2+(i-1)(s_i+E_i)\right)
 \le N(a-f_N+f_*)+3N^2 e_0+\sum_i iE_i .
 \end{split}
 \tag{C1}\label{eq:C1}
\end{equation*}
Indeed $s_i\ge-E_i$ and $v_i=i x_i-(i-1)x_{i-1}$ give
\[
 g_i^\top(v_i-q)\ge i(f_i-f_*)-(i-1)(f_{i-1}-f_*)+(i-1)s_i-E_i .
\]
Omit the terms of coefficient zero at $i=1$. The projection inequality
saves $\|r_i\|^2$, while recording the next point costs at most $5e_0$
in squared distance. Thus
\[
 2a\sum_i g_i^\top(v_i-q)
 \le 1-\|v_{N+1}-q\|^2+a^2\sum_i\|g_i\|^2-\sum_i\|r_i\|^2+5Ne_0 .
\]
Divide by $2a$ and telescope. Moving the support errors to the right gives
\eqref{eq:C1} since $(5/2)N^{3/2}\le3N^2$. Every term on the left is
nonnegative. If the gap is close to $a$, large changes of slope near a query
can therefore help us, provided their cost in supporting error is small enough.

\subsection{Choosing among opposite probes}\label{sec:pairs}

Fix a number of pairs $1\le m\le d$ and put
\[
 D_0=\lceil\sqrt d\rceil,\quad b=\lfloor\sqrt{1+\lfloor\log_2 m\rfloor}\rfloor,\quad
 \tau=\frac{b}{2^{26}N^2D_0},\quad
 u=\frac{\tau}{1024N^3},\quad \delta=u^2,\quad h=\frac{u}{64N^2}.
\]
In particular $b^2\le m\le d$, $h<1/(4N)$, and
$\delta\asymp\log(2m)/(N^{10}d)$ with universal constants.

For each $i<N$ draw $m$ fresh independent directions $w$ of norm at most one as in
Lemma~\ref{lem:directions} below. Obtain all supports $b_w^\pm$ at
$x_i\pm h w$ simultaneously. Choose a pair maximizing $\|b_w^+-b_w^-\|$,
breaking ties in index order. Call this maximum $d_i$ and take $g_i$ to be the
average of the chosen pair. Set $d_N=0$.

On accurate probes the midpoint inequality gives supporting error
$E_i=e_0+hd_i/2$ for $i<N$. Indeed the average of the two function values
is at least $f_i$, and the displacement term is
$h(b_w^+-b_w^-)^\top w/2$. By the parallelogram identity
$1-\|g_i\|^2\ge d_i^2/4$. Thus
\[
 ihd_i/2\le d_i^2/(16\sqrt N)+i^2h^2\sqrt N
\]
uses at most half the norm saving for the first term. It follows from
\eqref{eq:C1} that
\begin{equation*}
 \begin{aligned}
 \sum_i\left(\frac{1-\|g_i\|^2}{4\sqrt N}
 +\frac{\sqrt N}{2}\|r_i\|^2+(i-1)(s_i+E_i)\right)
 &\le N(a-f_N+f_*)+4N^2e_0+N^{7/2}h^2 .
 \end{aligned}
 \tag{C2}\label{eq:pairs}
\end{equation*}
Here $e_0<\delta/(1000N)$ directly from $P=4096dN$, and
$N^{5/2}h^2=\delta/(4096N^{3/2})$. The last two terms together cost
less than $N\delta/100$. Thus even poorly chosen directions give
$f_N-f_*\le a+\delta/100$ on accurate probes.

Suppose now that $f_N-f_*\ge a-\delta$. The right side of \eqref{eq:pairs}
is at most $2N\delta$. Therefore
\[
 d_i\le\sqrt{32N^{3/2}\delta}\le6Nu,\quad E_i\le\delta,\quad
 s_{i+1}\le2N\delta\quad(i<N),\qquad
 1-\|g_1\|^2\le8N^{3/2}\delta<1-.99^2 .
\]
Before the queries at step $i$ there is already a fixed compact set
\[
 \mathcal S_i=\{v:\|v\|\le1,\ f(y)\ge f_i+v^\top(y-x_i)-3N\delta
                          \text{ for every }y\in K\}.
\]
It contains $g_i$ and $g_{i+1}$ on this path, the latter by the definition
of $s_{i+1}$ and the next support inequality. For \emph{every} pair tested at
step $i$, applying the two probe inequalities at $x_i$ and the definition
of $\mathcal S_i$ at $x_i\pm hw$ gives
\[
 \sup_{v,v'\in\mathcal S_i} w^\top(v-v')
 \le \|b_w^+-b_w^-\|+2(3N\delta+e_0)/h
 \le 6Nu+2(3N\delta+e_0)/h<\tau .
\]
Taking the largest observed difference makes this simultaneous conclusion
possible. No randomness in the choice of subgradients is needed.

If $\mathcal S_i$ has diameter at least $1/(128N)$, fix a pair attaining it
before drawing the directions. The next lemma and a union bound show that,
except with probability at most $1/512$, at every such step some direction separates
that pair by at least $\tau$. Thus on accurate probes and this event, the
near-worst gap forces every diameter below $1/(128N)$. It follows that
$\sum_{i<N}\|g_{i+1}-g_i\|<1/128$ and
$a\|\sum_i g_i\|>.95\sqrt N$ by projection onto $g_1/\|g_1\|$. On the
other hand, summing the projected steps and using \eqref{eq:pairs} gives
\[
 a\Big\|\sum_i g_i\Big\|\le1+Ne_0+\sum_i\|r_i\|
 \le1+Ne_0+2N^{3/4}u<1.02 .
\]
This contradicts $N\ge2$. The gap is consequently below $a-\delta$ with
probability at least $.99$. Its expected excess over $a$ is at most
$-.99\delta+\delta/100+P^{-40}<-\delta/2$, using the bound of 2 on the
gap if estimation fails. We have proved both guarantees at error $a-\delta/2$
in $N-1$ rounds, with $2m$ subgradient queries or $2m(d+1)+1$ values
per round. Taking $m=1$ proves the upper bound of Theorem~\ref{thm:C}.

\begin{lemma}[A finite set of random probes]\label{lem:directions}
With the parameters of \S\ref{sec:pairs}, one can sample $m$ independent
rational vectors in $K$ using polynomial work and private bits in $d,N$
such that for any fixed $v$ with $1/(128N)\le\|v\|\le2$,
\[
 \Pr\{\max_w|w^\top v|<\tau\}\le 1/(512N).
\]
\end{lemma}

\begin{proof}
First use $w=Z/\|Z\|$ for a standard normal $Z$. Write $G$ for its
coordinate along $v$ and $R$ for the norm of the remaining coordinates.
These are independent. With $\theta=2\tau/\|v\|\le b/(2^{18}ND_0)$,
a miss at threshold $2\tau$ implies $|G|\le2\theta R$. The density
bound $1/\sqrt{2\pi}$ and $\mathbb E R\le\sqrt d$ give miss probability
at most $b/(2^{17}N)$. If $b\le64N$, raising this to power $m$ gives
at most $1/(2048N)$ since $b\le m$.

If $b>64N$, on $R\le 2\sqrt d$ and $b/16\le G\le b/16+1$ the test
succeeds. This has probability at least
\[
 \frac{3}{4\sqrt{2\pi}}e^{-(b/16+1)^2/2}\ge\frac1{8\sqrt m}
\]
by Markov's inequality for $R^2$, $b>128$ and $m\ge2^{b^2-1}$.
The probability all tests miss is at most $e^{-\sqrt m/8}<1/(2048N)$.

For finite bits use the one-dimensional construction of \S\ref{sec:7.3}
on $[-P,P]$ with cell width $P^{-100}$ and cumulative resolution
$2^{-\lceil 400\log_2 P\rceil}$. Compute unnormalized cell masses
within $P^{-400}$ before normalization. Coupling the cells as there
costs at most $P^{-80}$ per coordinate, including tails. A normal
vector has norm below $P^{-20}$ with probability at most $P^{-20}$
by the first coordinate. Away from these exceptions the vector error
is at most $\sqrt d P^{-100}$ and normalization costs at most
$2P^{20}$ times that error. Use zero for a zero vector and otherwise
round the normalized vector inward within $P^{-40}$. The total directional
error is less than $\tau/2$. Hence a hit at $2\tau$ is retained at $\tau$,
and $mdP^{-80}+mP^{-20}<1/(2048N)$ covers all exceptions.
\end{proof}

\subsection{The size of the improvement}\label{sec:window}

Fix $N=k$. With subgradient width $2\le Q\le d^c$, take
$m=\min(d,\lfloor Q/2\rfloor)$. Then $\log(2m)\asymp_c\log(2Q)$.
For values, $Q\ge d^{1+\gamma}$ for any fixed $\gamma>0$ allows
$m=\min(d,\lfloor(Q-1)/(2(d+1))\rfloor)$ and $\log(2m)\asymp_\gamma D_d$
eventually. The upper construction therefore improves on $1/\sqrt k$ by
at least a constant times the respective quantities in Theorem~\ref{thm:width}.

Conversely Lemma~\ref{lem:short} with $\xi=.002$ gives
$t^2=O_k(\log(2Q)/d)$. Its gap bound holds with probability at least
$.998$ on a fixed objective, so any smaller tolerance fails the probability
requirement. This also bounds the improvement when both guarantees are
required. For expectation alone take $\xi=.002/d$ and use the product
bound following \eqref{eq:B10}. This costs $O_{k,c}(D_d/d)$, which
is of the desired order for $Q\ge d^\gamma$. This proves
Theorem~\ref{thm:width}. The two failure budgets are different because a
constant probability loss in a lower bound on the mean would obscure
an improvement of order $D_d/d$.

For example, at a fixed polynomial cap admitting $m=d$, take
$\varepsilon_d=k^{-1/2}-\delta/2$ from \S\ref{sec:pairs}. Eventually
$k<\varepsilon_d^{-2}<k+1$, yet $k-1$ rounds suffice and are necessary.
The upper bound uses the prescribed horizon $k$ for this sequence.
The converse follows at the easier fixed tolerance $k^{-1/2}$ by
majorizing the cap along the sequence by a fixed polynomial in $d$.
A decrease by a sufficiently large constant times $D_d/d$
forces $k$ rounds by \eqref{eq:B10}. Theorem~\ref{thm:C} attains this depth. Thus the interval where the ceiling formula can overestimate the
depth has a definite order even though its leading constant is unknown.

\subsection{A deterministic choice of probe locations}\label{sec:coordinate}

For comparison we give a coordinate variant of \eqref{eq:C1}. This is the
path argument checked in Lean. It needs no randomness in the directions
and yields a smaller strict margin. Put $u=P^{-1}$, $h=P^{-4}$ and
$\delta_0=P^{-10}$. Keep the supports and projections of \S\ref{sec:path}.
At each $i<N$ obtain a central vector $c$ and a vector $b$ at each
$x_i\pm he_j$. If any $\|b-c\|>u$, take $g_i=(b+c)/2$ for the first
such neighbor. Otherwise take $g_i=c$. The former steps are called mixed.
For the purpose of \eqref{eq:C1}, take $E_i=e_0+2h$ on mixed steps and
$E_i=e_0$ elsewhere, including the final proof step. These are valid
by Lipschitzness. Suppose $f_N-f_*\ge1/\sqrt N-\delta_0$.

\noindent\textbf{Counting the mixed steps.}\enspace Let $\mathcal I\subseteq\{1,\ldots,N-1\}$ index the mixed steps, $m=|\mathcal I|$, and put
\[
 R=\frac{u^2}{8N},\qquad
 B_0=N\delta_0+3N^2e_0+\frac{N(N+1)}2 e_0 .
\]
The last step is central. Thus the right side of \eqref{eq:C1} is bounded above by
\[
 B_0+2h\sum_{i\in\mathcal I}i\ \le\ B_0+2Nhm.
\]
The two coefficients can be compared separately with $R$. Using $P=4096dN$ and $N\le P/4096$ gives
\begin{equation*}
 \frac{B_0}{R}\le\frac{8N^2}{P^8}+\frac{32N^3}{P^{22}}<\frac12,
 \qquad
 \frac{2Nh}{R}=\frac{16N^2}{P^2}=\frac{1}{2^{20}d^2}\le2^{-20}.
  \tag{C3}\label{eq:coefs}
\end{equation*}
All summands on the left of \eqref{eq:C1} are nonnegative. On each mixed step the parallelogram
identity gives $1-\|(b+c)/2\|^2\ge\|b-c\|^2/4>u^2/4$. If $m\ge1$, \eqref{eq:C1} would therefore imply
\[
 mR\ \le\ \frac{m u^2}{8\sqrt N}
 \ <\ \text{left side of~\eqref{eq:C1}}
 \ \le\ B_0+2Nhm
 \ <\ (1/2+2^{-20}m)R\ <\ mR .
\]
So $m=0$. Keeping $m$ in both estimates is essential. Charging every eligible index against a single
saving would cost $N(N-1)h/R=(N-1)/(2^{21}d^2)$ just for the mixed errors. This ratio is unbounded.

\noindent\textbf{Central steps.}\enspace Now the right side is $B_0\le 2N\delta_0$ because $4Ne_0\le\delta_0$. In particular
$1-\|g_1\|^2\le4N^{3/2}\delta_0<1-.99^2$ and $s_{i+1}\le2N\delta_0$ for $1\le i<N$.

For $y=x_i\pm he_j$ the next support gives $f(y)\ge f_i-s_{i+1}+g_{i+1}^\top(y-x_i)-e_0$. The neighbor
support gives $f(y)\le f_i+b^\top(y-x_i)+e_0$ and $\|b-g_i\|\le u$. Testing both signs proves
\[
 |(g_{i+1}-g_i)_j|\le u+(2N\delta_0+2e_0)/h .
\]
The sum of the Euclidean changes is at most $Nd(u+(2N\delta_0+2e_0)/h)<.01$. Projecting onto the
direction of $g_1$ gives $a\|\sum_i g_i\|>.95\sqrt N$. But summing the steps and using \eqref{eq:C1}
yields
\[
 a\Big\|\sum_i g_i\Big\|\le1+Ne_0+\sum_i\|r_i\|
 \le1+Ne_0+\sqrt{4N^{3/2}\delta_0}<1+Ne_0+1/P.
\]
Indeed $\sum_i\|r_i\|^2\le4\sqrt N\delta_0$ by \eqref{eq:C1}, so Cauchy--Schwarz bounds the residual
sum as displayed. The final recorded point is in $K$ and the $N$ rounding errors sum to at most $Ne_0$.
This contradicts $.95\sqrt N>1+Ne_0+1/P$ for $N\ge2$. Thus the gap is strictly below $1/\sqrt
N-\delta_0$ on the accurate event. The possible loss $2P^{-40}$ in expectation fits the slack.

\section{Two limitations of the high-accuracy argument}\label{sec:10}

These statements concern particular proof steps. Neither gives a lower bound on the logs for all
optimization algorithms.

\subsection{The cost of one-sided interpolation}\label{sec:10.1}

Suppose the interpolation test is required to dominate $p(0)$ by $\sum_i b_i p(t_i)$ for every
polynomial of degree below $N$ nonnegative on $[0,\rho]$, where $0<t_i\le\rho$, $b_i\ge0$. Suppose also
$\gamma_i t_i=\eta b_i$ and $\sum_i\gamma_i\le1$, $\eta>0$. Then
\[
                              \eta\le\rho/N^2.
\]
Indeed $T_N(\cos x)=\cos(Nx)$ defines a polynomial by the addition formula, with $T_N'(1)=N^2$ by the
limit at zero. The polynomial
\[
 p(t)=\frac{1-T_N(1-2t/\rho)}{2N^2t/\rho}
\]
has degree at most $N-1$ after removal of the zero at the origin, $p(0)=1$, and $0\le tp(t)\le\rho/N^2$
on this interval. Thus $1\le\sum b_i p(t_i)\le\rho/(\eta N^2)$.

\medskip
\noindent\textbf{Sharp constants for the two interpolation requirements.}\enspace
The bound is attained for domination alone. To see this, set
$t_j=\rho(1-\cos(j\pi/N))/2$ for $0\le j\le N$. Interpolate $t p(t)$ on these nodes
and differentiate at zero. Its value at $t_0$ is zero, so
$p(0)=\sum_{j=1}^N l_j p(t_j)$ with $l_j=t_j L_j'(0)$, where $L_j$ is the Lagrange
basis polynomial at $t_j$. The product formula gives sign $(-1)^{j-1}$ for $l_j$.
Keep just the odd indices with $b_j=l_j$. This dominates every nonnegative test.
For the polynomial above all discarded values vanish and $t_jp(t_j)=\rho/N^2$
at the retained nodes. Hence $\sum b_j/t_j=N^2/\rho$, giving equality with
$\gamma_j=\eta b_j/t_j$.

For \emph{exact signed} interpolation with $b_j=|l_j|$, the largest possible $\eta$ is
\[
 \frac{\rho}{N}\tan\!\left(\frac{\pi}{4N}\right).
\]
Writing $Q(t)=t p(t)$ identifies recovery of $p(0)$ with recovery of $Q'(0)$
from the values of a polynomial with zero intercept. For $N>1$ the extremal
polynomial and the normalized absolute derivative weights below also occur
in the endpoint slope design of Dette, Melas and Shpilev
\cite[full text, Theorems~2.1 and~3.1]{DMS} at $z=0$. We give the argument
in our normalization.

Put $\phi=\pi/(2N)$, $c=\cos\phi$ and $q(t)=T_N(c-(1+c)t/\rho)$.
Then $q(0)=0$, $|q|\le1$ on $[0,\rho]$, and $-q'(0)=N(1+c)/(\rho\sin\phi)$.
Apply the interpolation identity to $q(t)/t$ to get
$|q'(0)|\le\sum_j|l_j|/t_j\le1/\eta$. Equality holds on the $N$ positive nodes
$t_j=\rho(c-\cos(j\pi/N))/(1+c)$, $1\le j\le N$. The Lagrange weights at zero
have alternating signs starting positive, while $q(t_j)=(-1)^j$. All terms therefore
have the same sign, and normalizing $\gamma_j$ proves attainability.
The rational nodes used in \S\ref{sec:5.1} lose only a constant factor.
These are statements about polynomial tests. They do not assert that every such test
can arise from a convex Hessian.

\subsection{Positivity of the restoring scalar after smoothing}\label{sec:10.2}

Here is a converse explaining the $\sqrt{\lambda/\log\lambda}$ in \S\ref{sec:5.2}. It applies to
restoration \emph{uniform over bounded test functions}. Set $k=\lfloor\log_2\lambda\rfloor$,
$n=2^\lambda$, $t=1/(4096\sqrt\lambda)$, and let $Z$ be standard normal. Suppose an arbitrary real law
for $X$, independent of $Z$, satisfies for some $A\ge1$ and all measurable $|h|\le1$
\[
 \left|\mathbb E h(tX+\sqrt{1-t^2}Z)
       -\mathbb E(1+tZ/A)h(Z)\right|\le n^{-1}.
\]
Then $A=\Omega(\sqrt{\lambda/\log\lambda})$. There is no support or moment assumption on $X$. This
addresses a signed-to-positive approximation even after a small step has been smoothed.

Write $m=\lfloor\lambda/(128k)\rfloor$, $r=\lfloor\sqrt m\rfloor$ and $H_j$ for the monic normal
Hermite polynomials. Put $q=(H_m-r H_{m-1})^2$ and
\[
 h_0(y)=\mathbb E_W q((y+\mathrm i\sqrt{1-t^2}W)/t)
\]
with $W$ an independent standard normal. Odd imaginary terms vanish. Averaging at $y=tx+\sqrt{1-t^2}Z$
gives exactly $q(x)$, since $Z+\mathrm iW$ has every positive analytic moment zero by rotation
invariance. Using two independent real Gaussians, the conditional mean of the first given their
normalized combination with coefficients $t,\sqrt{1-t^2}$ is $t$ times that combination, by a
two-dimensional orthogonal rotation. Thus
\[
 \mathbb E(1+tZ/A)h_0(Z)
 =\mathbb E(1+Z/A)q(Z)
 =m!\,(1+r^2/m-2r/A).
\]
The last identity uses orthogonality and the multiplication recurrence of \S\ref{sec:5.2}. If $A\le
r/2$ the expression is at most $-2m!$.

To pass to bounded tests let $R=64\sqrt\lambda$. The generating function gives $H_j(w)=\mathbb
E(w+\mathrm i Z)^j$. The triangle inequality in $L^{2m}$ and the Gaussian moments therefore give
\[
 |h_0(y)|\le4\left(\frac{|y|+4\sqrt{2m}}{t}\right)^{2m}.
\]
Indeed apply the moment bound to each Hermite term with an independent auxiliary normal, using
$r\le\sqrt m$. On $[-R,R]$ this is below $n^{1/8}$ for large $\lambda$, since
$2m(19+\log_2\lambda)+2<\lambda/8$. For $|y|>R$ it is bounded by $n^{1/8}(|y|/R)^{2m}$. For a normal of
mean at most $R/2$ in absolute value and variance at most one, the expectation of this tail bound on
$|y|>R$ is below $n^{-100}$, even with a factor $1+|y|$. In fact write $y=a+bZ$, $|a|\le R/2$, $0\le
b\le1$. On this event $|Z|>R/2$ and $|y|\le2|Z|$. Use $(2|Z|/R)^{2m}\le\exp(8mZ^2/R^2)\le\exp(Z^2/16)$
and integrate the normal tail.

The hypothesis at the indicator of $|y|>R/4$ gives $\Pr(|tX|>R/2)\le 4/n$, since conditionally on that
event the tail probability is at least $1/2$ and the signed normal tail is below $1/n$. Now use
$h=h_0\mathbf 1_{[-R,R]}/n^{1/8}$. After rescaling, the actual expectation is at least
$-n^{-100}-4n^{-7/8}$ by $q\ge0$ on the moderate part and the uniform bound elsewhere. The signed
expectation would be at most $-2m!+n^{-100}$ if $A\le r/2$. This contradicts error at most $n^{-7/8}$.
The converse follows. The estimate in \S\ref{sec:5.2} also applies to $|h|\le1$ at this $t$ and
supplies the matching order of $A$. Requiring only the actual algorithm's integrands may permit other
laws.

\section{Comparison and scope}\label{sec:11}

\subsection{What the point-query construction already implies}\label{sec:11.1}

It is useful to separate the role of the extra coordinate in \eqref{eq:B4} from the rate
calculation. Even an unlifted support can hide values and gradients at a point. Its difficulty
appears when a query is in the known span and an entire neighborhood must agree. We give the
point calculation to make this distinction precise.

The point-query argument uses the same projections as \S\ref{sec:9} and the ratios
\[
 b=\frac{1-t}{1+t},\qquad c_*=\frac{1+t}{2},\qquad
 w_i=b^{i-1},\qquad a_i=A w_i .
\]
For the leading constant, replace the normalization $A=\sqrt t/2$ by
$A=(\sum_{j=0}^{N-1}b^{2j})^{-1/2}$. The comparator $u=\sum a_i h_i$ now has norm one and $t\sum_{j\ge
i}a_j\le c_*a_i$ since $t/(1-b)=c_*$. Use the two families of scores in \eqref{eq:B4} with $C=c_*$, the
above weights, and \emph{no} extra coordinate. At $u$ both scores are nonpositive. For point queries
the regularity condition $|h_j^\top y|\le t\|P_i y\|$ for $j\ge i$ suffices.

At a regular center the relaxed current support is $\|P_i y\|$. Dividing by $w_i a_i$ and setting
$R=\|P_i y\|/a_i$, the two visible lower lines $1-tR,R-c_*$ meet at
\[
 R_0=\frac{3+t}{2(1+t)},\qquad
 M_0=\frac{(1-t)(2+t)}{2(1+t)}.
\]
For a later ratio $s=b^{j-i}\le b$, the future lines are bounded above by $s(s+tR)$ and $s(R-sc_*)$.
Their slopes lie in $[-t,1]$. The minimum deficits occur at the crossing and equal
\[
 (1+s)(1-s-tR_0),\qquad (1-s)(R_0-(1+s)c_*).
\]
Each is at least $t(1-t)/4$ by $1-b-tR_0=t(1-t)/(2(1+t))$ and $(1+b)c_*=1$. These comparisons are
independent of $A$.

For completeness, let $\sigma_*=w_Na_Nt(1-t)/64$. Subtract $\sigma_*\|v\|^2/2$ in each support
maximization. For an older support and fixed old component $v_0$ as in \S\ref{sec:9.2}, the remaining
maximizer points along $P_i y$ with length $\min(\|P_i y\|/\sigma_*,\sqrt{1-\|v_0\|^2})$, or is zero at
zero residual. It obeys all dropped slabs. Thus the maximizing vectors as well as the values agree. For
score vector $F$ use the second smoothing
\[
 \max_{p\ge0,\ \sum p_j\le1}\{p^\top F-\sigma_*\|p\|^2/2\}.
\]
Both maximizers are unique projections of scaled inputs onto closed convex sets. Projection is
continuous by the two projection inequalities at two inputs, added together. Bounding increments with
old and new maximizers gives the maximizing vector as the gradient with respect to each linear input.
The resulting function is convex and $1$-Lipschitz since these weights form a subprobability vector. It
is nonnegative and vanishes at $u$.

Each smoothing costs at most $\sigma_*/2$ in value. Before smoothing, every future score trails a
visible one by at least $16\sigma_*$. After the first smoothing the margin still exceeds $\sigma_*$. A
positive mass on a future score could be shifted to a better visible one with positive directional
derivative, since the quadratic penalty costs at most $\sigma_*$ per unit moved. Thus both the exact
value and gradient use only visible scores. At a regular last probe the gap is at least
\begin{equation*}
 A b^{2(N-1)}\left[\frac{(1-t)(2+t)}{2(1+t)}
                         -\frac{t(1-t)}{64}\right].
  \tag{P}\label{eq:P}
\end{equation*}
Use the finite rounding in \S\ref{sec:9.1} with $p<t$ and $q=(p+t)/2<t$ and couple as in
\S\ref{sec:9.5} to handle arbitrary query maps. For example take $t=2p/(1+p)$. For the leading constant increase $U$ in Theorem~\ref{thm:neighborhood} by $\log d$.

At polynomial width in the inverse-polynomial range $t\asymp1/b_d$. Since $A\ge1/\sqrt N$, $-\log
b\le3t$ for $t\le1/2$, and the bracket tends to one, \eqref{eq:P} is at least $\exp(-6t(N-1))/(2\sqrt
N)$ eventually. With $z=\log_+(\sqrt t/\varepsilon)$ and $N-1=\lfloor
k\min\{\varepsilon^{-2},(1+z)/t\}\rfloor$, $k=1/4096$, the two cases in \S\ref{sec:9.8} thus give
\eqref{eq:B9} for point queries. For $Nt=o(1)$, \eqref{eq:P} gives $(1-o(1))/\sqrt N$ as a lower
estimate. For fixed $N$ this also gives the eventual integer lower bound by comparison with
the strictly smaller tolerance, using failure probability tending to one.
For small $Nt$ this estimate loses order $Nt$, compared with order $(Nt)^2$ in \eqref{eq:B10}. Even $A=\sqrt t/2$ suffices for the order at $\varepsilon=d^{-1/4}$, since $\log(\sqrt
t/\varepsilon)=\tfrac14\log D_d+O(1)$ and a small multiple of $b_d\log D_d$ steps spends only a small
multiple of $\log D_d$ in the exponent.

The high-accuracy argument extends to very large widths as well.
Use $t=2p/(1+p)$ and the unit comparator. The bracket in \eqref{eq:P} is at least
$(1-t)/2$, $A\ge\sqrt{1-b^2}\ge\sqrt t$ and $b=(1-p)/(1+3p)$ gives
$-\log b\le4U/d+8\sqrt{U/d}$. Thus \eqref{eq:P} is at least
$(1-t)\sqrt t\,b^{2(N-1)}/2$. In \eqref{eq:B8} replace $M$ by $1-t$ and
$B$ by $-2\log b$. The same numerator and denominator estimates, up to constants,
give the point-query order in \S\ref{sec:9.7}.

Thus the point-query lower rates follow from the unlifted construction.
Section~\ref{sec:9} additionally quantifies agreement on \emph{whole neighborhoods} by a positive lift,
including at zero residual. It gives a finite hard distribution, requires only event-level
measurability for the probability conclusion, and constructs strictly convex $C^\infty$ witnesses by
local smoothing. The upper margin for rounded observations in \S\ref{sec:0.4} and the
high-accuracy upper bound have separate proofs.

\subsection{Classical comparisons and the Euclidean threshold}\label{sec:11.2}

\noindent\textbf{Sequential depth and the last iterate.}\enspace
Drori and Teboulle~\cite[Assumption~A.1 and Theorem~A.1 in the full text]{DT}
obtain $LR/\sqrt N$ at the $N$th point of a sequential span method.
This restriction rules out arbitrary parallel probes away from the span.
The running-average transfer is the deterministic uniform-weight case of
Cutkosky~\cite[Algorithm~1 and Theorem~1]{Cutkosky}. Zamani and Glineur~\cite{ZG},
Algorithm~5.1 and Theorem~5.1,
attain last-iterate error $BR/\sqrt{T+1}$ after $T$ projected steps with bounded ideal
subgradients and initial distance at most $R$. At $B=R=1$, $T=N-1$ this leaves no slack
for inexact supports. Randomized finite differences for such supports are classical
\cite[Algorithm~2 and Lemma~10 of the full text]{LSV}. At each probe all forward
differences share one grid point. The issue in \S\ref{sec:0.4} is how to
absorb their error at equality without another round. The midpoint cancellation and the
diameter test give the required strict margin.

\noindent\textbf{Adaptivity, dimension and geometry.}\enspace The cube setting of Nemirovski~\cite{Nemirovski} is discussed in \cite[\S1.2]{BJLLS}. Balkanski and
Singer~\cite[Theorem~1]{BS} use the cube $[-D/(2\sqrt n),D/(2\sqrt n)]^n$ of Euclidean diameter $D$.
Their displayed error threshold is $GD(1/(2\sqrt{r+1})-(r+1/2)\log n/\sqrt n)$ with failure probability
$\omega(1/n)$. The leading term is a direct precedent. The allowed probes, probability and depth range
differ here.

Woodworth and Srebro~\cite[Theorem~1]{WS} give an expected sequential call lower bound $\Omega(L^2
B^2/\varepsilon^2)$ in sufficiently high dimension for Lipschitz bound $L$ and radius $B$. In the
stochastic oracle-graph model, Woodworth, Wang, Smith, McMahan and Srebro~\cite[Theorem~1]{WWSMS}
obtain a depth term of order $\min\{LB/\sqrt D,HB^2/D^2\}$, with dimension depending also on the graph
size. Converting it to a statement for width $d^a$ requires checking that dependence.
Kerger~\cite[Theorems~1 and~4]{Kerger} obtains a deterministic total exact-value lower
bound of order $d^2/\log(d+1)$ at accuracy $\varepsilon_0/\sqrt d$. A total call count
alone does not imply the integer bound for randomized batches. Zhang et al.~\cite[Theorems~5 and~6]{ZZQL}
give a randomized exact-value lower bound of order
$d s/\log s$, $s=\min(d,\varepsilon^{-2})$, for sufficiently small error.
Their model uses Lipschitz constant two, jointly measurable query maps and
a success threshold of $1/2$.
Dividing the objective and tolerance by two converts the normalization.
In that model a $T$-round value algorithm can be serialized in $TQ$
calls. At $1/d$ this forces $Q=\Omega(d^2/(T\log d))$.
The estimate puts a substantial constraint on work even though it permits
small $T$ at large width.

For local oracles at $p=2$, Diakonikolas and Guzm\'an~\cite[Theorems~3, 10 and Remark~11]{DG} give the
implicit scale $\min\{1/(200\varepsilon^2),\varepsilon\sqrt d/(32\sqrt{\log(MK/\gamma)})\}$ with depth
parameter $M$, batch size $K$ and their probability parameter $\gamma$. Reaching the sequential order
in this estimate uses dimension of order $\varepsilon^{-6}$ up to logarithms.

Nie, Shyam and Bullins~\cite[Theorem~18]{NSB} require queries and output
in the intersection of the unit $\ell_p$ ball with
$\{\|x\|_\infty\le4d^{-1/p}\}$. Their condition (81) at $p=2$
retains a logarithm in the width and depth. Their result concerns
a restricted set even at this endpoint.

Bubeck, Jiang, Lee, Li and Sidford~\cite[Theorem~1]{BJLLS} give a $1/(4\sqrt N)$ lower threshold for
\emph{queried points} when $N\log N\sqrt{C\log d/d}\le1/4$, $C=12+4\log_d(Q/\rho)$, at failure
parameter $\rho$. Reserving one more batch for the output gives the fixed-power lower exponents below
$1/4$ and at equality under their conventions. Indeed use a small multiple of $d^{2\alpha}$ when
$\alpha<1/4$ and of $\sqrt d/(\log d)^{3/2}$ at equality. Their Theorem~4 gives a
$\widetilde O(d^{1/3}\varepsilon^{-2/3})$ upper scale in unit parameters for global differentiable
functions with a minimizer in the ball.

\noindent\textbf{Smoothing, reweighting and ball optimization.}\enspace Duchi, Bartlett and Wainwright~\cite[Corollary~2]{DBW} give expected error at most $10L_0 R
d^{1/4}/T+5L_0R/\sqrt{Tm}$ with Gaussian smoothing and batch parameter $m$. This gives the $\sqrt d$
scale at the endpoint with enough width. Carmon et al.~\cite[Theorems~6 and~20]{Ball}
establish the $(R/r)^{2/3}$ movement scale, with logarithms for the upper bound.
Their lower bound concerns the first queries of a ball optimization algorithm at a specified
dimension and error. The \href{https://arxiv.org/pdf/2003.08078}{full text}, Definition~20, Theorem~24
and Appendix~H, treats the stronger radius-local interface. Theorem~\ref{thm:neighborhood}
tracks the width, neighborhood radius, smoothness and error together for simultaneous batches.
Carmon, Hausler, Jambulapati, Jin and Sidford~\cite[Theorem~1 and \S3.1]{CHJJS} treat exact
ball minimization by adaptive acceleration. Its initialization cost must also be controlled
when applying it at changing accuracy.

Carmon et al.~\cite[full text, Definition~2, Lemma~1 and Theorem~1]{ReSQue} control the second moment when reusing
Gaussian queries within the smoothing radius. Their stochastic query depth is
$O(d^{1/3}\kappa^{2/3}\log^3(d\kappa))$ in the condition parameter $\kappa$. Jambulapati, Sidford and
Tian~\cite[Theorem~4]{JST} address computational depth as well as query depth.
Sections~\ref{sec:0.1}--\ref{sec:0.3} spend polynomial width on likelihood moments for a radius of order
$\sigma_\delta\sqrt{\log(2d)}$. A uniform field from one batch suffices throughout a local solve. The
acceptance and distance estimates then cost $O(r^{-2/3})$ per phase with a geometric sum. The guarantee
here concerns adaptive rounds with substantial sequential local work.

The NeurIPS abstract of Chen, Graur, Sidford and Zhang~\cite{CGSZ} includes $p=2$ in the
$p\ge2$ statement at $\varepsilon=d^{-1/4}$. Their poster describes polynomially many
value and subgradient queries per round and displays the upper bound
$\widetilde O(d^{1/3}\varepsilon^{-2/3})$ for $p\ge2$. Thus the Euclidean exponent at the
threshold is shared. These statements suppress logarithms and do not by themselves compare
the saving in \S\ref{sec:0.3} or the cost of using only one interface.

\subsection{The inverse-linear regime}\label{sec:11.3}

In the \href{https://proceedings.neurips.cc/paper_files/paper/2019/file/3c0cd9bcd0686e8bc0a9047eae120cc5-Paper.pdf}{NeurIPS
proceedings, \S1.2} of~\cite{BJLLS}, Bubeck and coauthors propose optimality of the
$d^{1/3}\varepsilon^{-2/3}$ scale on $[d^{-1},d^{-1/4}]$. The
\href{https://arxiv.org/pdf/1906.10655}{full text, \S1.2} uses $[d^{-1},d^{-1/2}]$. A
logarithmic saving at the wider endpoint is compatible with optimality up to logarithms.
At $\varepsilon=1/d$ both intervals predict power one. Theorem~\ref{thm:A} gives
\[
 T=O\!\left(\sqrt d\,(\log d)^{11/4}/(\log\log d)^{1/4}\right),
 \qquad (\log d)^k T=o(d)\quad\text{for every fixed }k.
\]
In fact at any fixed $\alpha>1/4$ in the proposed range the predicted power
$(1+2\alpha)/3$ exceeds $1/2$. This comparison concerns depth. It leaves open the work
needed at optimal depth.

\medskip
\noindent\textbf{Global gradient oracles.}\enspace
Restrict a globally $1$-Lipschitz convex function with a minimizer in $K$ to $K$.
The minimum is unchanged and every global subgradient is a legal interior reply.
At $1/d$ Theorem~\ref{thm:A} uses width at most $d^c$ eventually for one fixed $c$.
Fixing the private bits gives a strategy on reply histories, padded if necessary
to its worst-case width and depth. This covers the differentiable global class
of~\cite{BJLLS}. Requiring a queried output costs at most one more batch.
Even at $d^{-1/2}$ the conjectured and optimal powers are $2/3$ and $1/2$.

\section{Scope of verification}\label{sec:12}

Theorems~\ref{thm:A}--\ref{thm:neighborhood} have analytic proofs. The Lean~4
development proves the round bound for the specified Gaussian schedule,
the sum of the dyadic phase lengths, Hermite walk identities and the
quadratic-form bounds in \eqref{eq:17}--\eqref{eq:18} given inverse,
order and update hypotheses. It also proves a strict gap for paths
satisfying the coordinate support, mixing, projection and rounding
conditions in \S\ref{sec:coordinate}.

For an abstract feasibility relation it derives the eventual integer
optimum from implementation and finite lower-bound hypotheses. The
latter use the geometric score in \eqref{eq:B1} at $C=1$ with a unit
comparator, multiplied by a retention factor at most one. To see why the
new estimate suffices, fix $N$ and use $U=\log(1000(Q+1)d^3)$ in
Lemma~\ref{lem:short}. This increases the angle and still gives failure
probability at most $.002/d$. The geometric score is at most
$(1-t)/\sqrt N$ since $b^{N-1}/\sqrt{\sum_{j=0}^{N-1} b^{2j}}\le1/\sqrt N$.
Eventually $11N^2t^2\le t$ at polynomial width. This comparison is analytic.

The dimension exponent similarly assumes feasibility of the upper
schedules and estimates on the angle and the finite gap. The limit
$T/\sqrt d\to0$ at $d^{-1/4}$ additionally uses feasibility of the
local schedule. The formalization does not construct the oracle algorithms
or the hard distribution. In particular the probability and work analyses,
the gain in Theorem~\ref{thm:width} and the growing integer range from
\eqref{eq:B11} rely on the arguments in this paper.

The companion program checks finite instances of the algebra, including
the measured denominator in \eqref{eq:17}, the quadrature moments and the
inequalities for opposite probes and tilted supports. Its small numerical
examples use reference optima in some decisions and do not run the
worst-case sampling schedules.

\section*{The remaining logarithmic gaps}
\addcontentsline{toc}{section}{The remaining logarithmic gaps}

At $1/d$ the two powers of $d$ agree. Can one attain $O(\sqrt{d\log d})$
rounds with polynomial width and work per round? At $d^{-1/4}$ even the
factor of order $D_d^{1/6}/\log D_d$ separating the two bounds is
unexplained. The limitations in \S\ref{sec:10} concern specific steps of
the Gaussian construction and leave both questions open.

\paragraph{Author contributions and use of AI.}
Qian Peng and Peiwei Wu conceived the research program, formulated the cross-domain mathematical transfers and proof strategy, reviewed the manuscript, and take full responsibility for its content. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean~4 formalization, and manuscript preparation and editing.

\end{document}